\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=2.5cm]{geometry}
\usepackage{graphicx,booktabs,longtable,array,xcolor}
\usepackage{fancyvrb,fvextra}
\usepackage[framemethod=default]{mdframed}
\usepackage{cite}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\graphicspath{{../figures/}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rot}{\operatorname{Rot}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\DeclarePairedDelimiter{\floor}{\lfloor}{\rfloor}
\DeclarePairedDelimiter{\ceil}{\lceil}{\rceil}
\theoremstyle{definition}

\definecolor{idearule}{HTML}{6366F1}
\definecolor{ideabg}{HTML}{EEF2FF}
\usepackage{xurl}
\newmdenv[nobreak=true,linecolor=idearule,backgroundcolor=ideabg,topline=false,bottomline=false,rightline=false,linewidth=3pt,innertopmargin=6pt,innerbottommargin=6pt,skipabove=8pt,skipbelow=8pt]{ideabox}
\newcommand{\idea}[1]{\textbf{#1.}\ }

\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\ev}{eval}
\DeclareMathOperator{\supp}{supp}

 \usepackage{authblk}

\title{The exact diameter of the symmetric group $S_n$ with LRX generators}

\newcommand{\emailat}[2]{{\normalfont\ttfamily #1\,$\bullet$\,#2}}

\author[1]{S.~Uskov}
\author[2]{A.~Chervov}
\author[3]{F.~Levkovich-Maslyuk}
\author[4]{I.~Litvak}
\author[5]{A.~Smolensky}
\author[6]{A.~Soibelman}
\author[7]{D.~Taha}
\affil[1]{Independent researcher\\
  \emailat{specm32}{gmail.com}}

\affil[2]{Institute Imagine, Paris, France\\
  \emailat{al.chervov}{gmail.com}}

\affil[3]{Centre for Mathematical Science,
  City St George's, University of London,
  Northampton Square, EC1V 0HB, London, UK\\
  \emailat{fedor.levkovich}{gmail.com}}

\affil[4]{Independent researcher\\
  \emailat{Vanya.litvak}{gmail.com}}

\affil[5]{Neapolis University Pafos, Cyprus\\
  \emailat{andrei.smolensky}{gmail.com}}

\affil[6]{IHES, France\\
  \emailat{asoibelman}{gmail.com}}

\affil[7]{Max Planck Institute for Mathematics in the Sciences, Leipzig, Germany\\
  \emailat{diaaeldin.taha}{mis.mpg.de}}

\date{}

\begin{document}
\maketitle

\begin{abstract}
We consider the undirected Cayley graph of the symmetric group $S_n$ with respect to the cyclic
shift $L$, its inverse $R$, and the transposition $X$ of the first two positions. We prove
that its diameter is given by $n(n-1)/2$ for every $n\ge4$, thus settling a conjecture open since at least 2011. This is done by separately establishing sharp upper and lower bounds, invoking a variety of combinatorial and group-theoretic arguments which leave a finite set of special cases that are verified in the accompanying C++ code. We also provide a Lean formalization of the results.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:statement}

\paragraph{The problem and main results.} In this paper we consider the following group-theoretic problem. 
Take a row of $n$ cards labelled $0,1,\dots,n-1$, and allow three moves:
\begin{itemize}
\item $L$: move the first card to the end, $(x_0,x_1,\dots,x_{n-1})\mapsto(x_1,\dots,x_{n-1},x_0)$;
\item $R=L^{-1}$: move the last card to the front;
\item $X$: exchange the first two cards, $(x_0,x_1,x_2,\dots)\mapsto(x_1,x_0,x_2,\dots)$.
\end{itemize}
What is the largest number of moves that may be needed to turn one arrangement into another,
moving optimally?

Equivalently, in more formal terms, this problem is about the diameter of the Cayley graph of the permutation group with the three generators $L,R,X$. Let $\Gamma_n$ be the undirected Cayley graph of $S_n$ with respect to
the cyclic shift $L$, its inverse $R$, and the transposition $X$ of the first two positions. Its
vertices are the $n!$ arrangements, and two arrangements are adjacent when a single move turns one
into the other. The question asks for the \emph{diameter} $\diam\Gamma_n$, the largest distance
between two vertices. Throughout we put
\[
N=\binom n2=\frac{n(n-1)}2 .
\]
In this work we establish the following theorem.

\begin{theorem}\label{thm:main}
For every $n\ge4$ the diameter of $\Gamma_n$ equals $N$. The distance $N$ is attained, for
example, between $e=(0,1,\dots,n-1)$ and $p^\ast=(1,0,n-1,n-2,\dots,2)$.
\end{theorem}

The theorem amounts to two inequalities. Denoting the distance between elements $a$ and $b$ by $d(a,b)$, we have a \emph{lower bound}, $d(e,p^\ast)\ge N$, and an
\emph{upper bound}, stating that every arrangement can be reached from $e$ in at most $N$ moves.
Since $\Gamma_n$ is vertex-transitive (Section~\ref{sec:conv}), the upper bound gives
$\diam\Gamma_n\le N$.

\paragraph{Motivation and context.}  One of the motivations to attack this problem is that it can be viewed as a step towards the much more difficult task of proving a general Babai-type conjecture: a polynomial upper bound on the diameter of $S_n$ with \textit{any} generating set \cite{BabaiSeress1988,BabaiSeress1992,BabaiBealsSeress2004,BreuillardGreenTao2011,HelfgottSeress2014}. We hope that the present work together with rigorous proofs of diameter results for particular generators (many of which were recently conjectured in \cite{cayleypy-growth}) will ultimately bring this goal closer. Further interest in the kind of question we consider here comes from the fruitful idea of viewing word decomposition problems in finite groups as a reinforcement learning environment, and from recent interest in AI-assisted exploration of similar questions \cite{ CayleyPyCube2025,CayleyPyHolography2026,DouglasFraserTaliente2025,HeYau2022,McAleerEtAl2019DeepCube,AgostinelliEtAl2019DeepCubeA,Takano2023EfficientCube,Johnson2018RubiksGuidance,BarketEtAl2026CayleyGraphs}.

\bigskip
\paragraph{AI assistance.} The proof provided in this paper is mostly AI-generated with the help of our agentic system tailored for mathematical discovery (see section \ref{sec:ai}). The proof is accompanied by a Lean formalization. We hope to provide a clearer exposition as well as to simplify the proof in the future. 




\subsection{Related work}

\paragraph{The sequence and the conjecture.}
The diameters $\diam\Gamma_n$ form the OEIS sequence A186783~\cite{oeis}, created by
T.~Bartoletti in 2011. Its terms are listed there up to $n=13$:
\[
0,\ 1,\ 2,\ 6,\ 10,\ 15,\ 21,\ 28,\ 36,\ 45,\ 55,\ 66,\ 78\qquad(1\le n\le 13).
\]
The conjecture $\diam\Gamma_n=\binom n2$ for $n>3$ was recorded in the entry by
P.~W.~Alexandersson in 2020~\cite{oeis}. The entry also records the conjecture
that the farthest element is unique and equals $(1\,2)(3\,n)(4\,n{-}1)\cdots$ in one-based cycle
notation, which is our $p^\ast$.

\paragraph{Computational approach and earlier bounds.}
In \cite{cayleypy} Chervov et al.\ use $\Gamma_n$ as a benchmark for machine-learning pathfinding on large Cayley
graphs. They give computational support for the conjecture, identify the
conjectured farthest element, and produce a word for it of length $\binom n2$, so that
$d(e,p^\ast)\le\binom n2$. They also rigorously prove weaker bounds:
\[
\frac{n(n-1)}2-\frac n2\ \le\ \diam\Gamma_n\ \le\ \frac{n(n-1)}2+3n .
\]
 Our theorem~\ref{thm:main} closes the gaps (which are of order $n$) between these bounds and the actual diameter. 

\paragraph{The sharp lower bound.}
Antiufeev~\cite[Theorem~2]{antiufeev} bounds from below the word length of the $n$ elements
$s\,(1\,n\,\cdots\,2)^i$, $1\le i\le n$, where $s$ is the full reversal. These are the cyclic
rotations of the reversed arrangement $(n-1,n-2,\dots,0)$, and $p^\ast$ is one of them. From this
he proposed a proof of the sharp lower bound $\diam\Gamma_n\ge\binom n2$.
As that proof has not been verified in Lean, we prove the lower bound independently in
Section~\ref{sec:lower} and Appendix~\ref{app:lower}, without using results of that paper.
Our argument only concerns the single element $p^\ast$, which suffices for the diameter.

\paragraph{Directed LX case.} A closely related problem is establishing the diameter of the same Cayley graph for the case with only $L$ and $X$ generators -- viewing it now as a directed graph. This question, open since
the 1960s, goes back to Glushkov~\cite{glushkov1968}, who raised it in connection with the
completeness of systems of operations in digital computers. Pogorelov obtained quadratic
bounds~\cite{pogorelov1973}, and Zubov established the asymptotics
$\diam\vec\Gamma_n\sim\tfrac34n^2$, where $\vec\Gamma_n$ denotes the directed Cayley graph of $S_n$
with respect to $\{L,X\}$ (see the survey~\cite{glukhov-zubov} for these and related results).
The exact values form the OEIS sequence A039745~\cite{oeis-lx}. Exhaustive computations up to
$n=15$ led Chervov et al.\ to conjecture an exact formula~\cite[Conjecture~11]{cayleypy-growth}. In our recent work~\cite{lx-hexagon} we proved this conjecture rigorously with AI-assisted tools, in particular using the same agentic system that provided the LRX proof in the present paper.

\paragraph{Classical ingredients.}
Our proof also uses a number of classical combinatorial results relevant to this problem. Let us briefly review them here. First, if any two adjacent cards could be exchanged at unit cost, the problem would be sorting by
adjacent transpositions, where the length of a permutation $\pi$ of $b$ elements equals its inversion number~\cite[Proposition~1.5.2]{coxeter},
\[
I(\pi)=\#\{(i,j):0\le i<j<b,\ \pi(i)>\pi(j)\}.
\]
 In our case, due to availability of the cyclic shifts, exchanges are
naturally counted in the affine symmetric group of type $\widetilde A_{n-1}$, whose
length function is given by an explicit inversion formula~\cite{bjorner-brenti}. The general
theory of Coxeter groups~\cite{coxeter} provides the deletion property and Bruhat order we use in
the upper bound.

The rotations are controlled by the total displacement of the cards. For finite permutations
this corresponds to the quantity known as Spearman's footrule, which satisfies the Diaconis--Graham
inequality~\cite[Theorem~2]{diaconis-graham}:
\[
D(\pi)=\sum_{i}|\pi(i)-i|,\qquad I(\pi)+\rk(\pi)\le D(\pi),
\]
where $\rk(\pi)$ is the minimal number of arbitrary transpositions realising a given permutation. The footrule is twice the
depth of a permutation, studied by Petersen and Tenner~\cite{depth}, and permutations attaining
equality in the Diaconis--Graham lower bound are the shallow permutations characterized by
Berman and Tenner~\cite{berman-tenner}. We prove the affine analogue of this inequality (needed to prove our upper bound), and use the structure of shallow involutions in the extremal cases.

Two further classical facts enter. The constraints satisfied by the energy-minimizing lift (explained in detail in the corresponding section) form a majorization condition, which
Rado's theorem relates to the permutohedron~\cite{majorization}. The two-colour rule we use in the lower bound is
an instance of Harary's structure theorem for balanced signed graphs~\cite{harary-kabell}; see
also~\cite[Section~5.2]{balance-proof}.

\paragraph{Note added.} We learned that, after our proof was completed, A. Guerrieri also independently obtained \cite{GuerrieriInPreparation} a proof for the LRX diameter as well as several related conjectures from \cite{cayleypy-growth}.

\subsection{Examples for small $n$}

For illustration let us collect a few examples at small values of $n$. For $n=4$ we have the farthest element $p^\ast=(1,0,3,2)$, and the word $XLLXRR$ of $6=\binom42$ letters takes $0123$
to $1032$; no shorter word does (Figure~\ref{fig:cayley4}).

\begin{figure}[ht]
\centering
\includegraphics[width=.95\textwidth]{cayley4.pdf}
\caption{$\Gamma_4$ (24 vertices) arranged by distance from $e=0123$. Solid edges: $L/R$; dashed:
$X$. The layers have $1,3,5,6,5,3,1$ vertices; the only vertex at distance $6$ is $1032=p^\ast$.}
\label{fig:cayley4}
\end{figure}

More generally, breadth-first search for small $n$ gives:
\begin{center}
\begin{tabular}{lccccccc}
\toprule
$n$ & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
\midrule
$\diam\Gamma_n$ & 2 & 6 & 10 & 15 & 21 & 28 & 36\\
$\binom n2$ & 3 & 6 & 10 & 15 & 21 & 28 & 36\\
vertices at maximal distance from $e$ & 2 & 1 & 1 & 1 & 1 & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}
For $n=3$ the diameter formula fails (from $012$ everything is reached in two moves), so the condition
$n\ge4$ is needed. For $4\le n\le9$ one can easily check explicitly that the farthest vertex from $e$ is unique and equals $p^\ast$
(Figure~\ref{fig:profiles}).

\begin{figure}[ht]
\centering
\includegraphics[width=.75\textwidth]{distance_profiles2.pdf}
\caption{Fraction of vertices at distance $d$ from $e$, plotted against $d/\binom n2$. The last
point of every curve is the single vertex $p^\ast$.}
\label{fig:profiles}
\end{figure}

\subsection{Organization of the paper}

Section~\ref{sec:strat} describes the overall proof strategy. Section~\ref{sec:conv} introduces the cursor model and our conventions for permutations and words.
Section~\ref{sec:lower} proves the lower bound; Appendix~\ref{app:lower} supplies the full
two-colour and cursor-projection arguments.
Section~\ref{sec:tools} constructs and estimates the words for the upper bound
(Figure~\ref{fig:proof-map} shows the dependencies between its cases).
Section~\ref{sec:certificate} justifies the finite certificate, and Section~\ref{sec:finish}
assembles the cases and explains how to reproduce the computation.
Appendices~\ref{app:background}--\ref{app:bruhat} retain proofs of background results, and
Appendix~\ref{app:code} contains the complete certificate.

\subsection{AI statement and agentic system}
\label{sec:ai}

Key steps of the proof, as well as the Lean formalization, were obtained by our agentic system powered mainly by GPT-6 Astra. For preparation of the text we also used Claude Opus 5.5. The text of the paper is mainly AI-generated, with human edits mostly in the abstract and introduction. 

\paragraph{Agentic system.} 

The proof presented in this paper was obtained mainly by using an agentic system developed primarily by one of the authors (S. Uskov), available at the public GitHub repository (\href{https://github.com/snow-ghost/research-team/}{link}). It is described in more detail in our previous submission that contains the proof for the LX diameter problem \cite{lx-hexagon}. The system is tailored to obtaining rigorous proofs, together with Lean formalizations, with some human orchestration.

\section{Strategy of the proof}
\label{sec:strat}

It is convenient to keep the cards fixed on a circle of $n$ places and to let $L$ and $R$ move a
cursor instead (Section~\ref{sec:conv}). A word then consists of \emph{exchanges} (letters $X$),
which change the relative position of the cards, and \emph{rotations} (letters $L,R$), which only
move the cursor. Both bounds come from counting these two kinds of letters separately.

\paragraph{Lower bound.} The constant $N$ already appears when only adjacent exchanges are
counted. Reversing $n$ cards by exchanges of \emph{adjacent} cards takes
exactly $\binom n2$ exchanges, by the standard equality between adjacent-transposition length
and inversion number~\cite[Proposition~1.5.2]{coxeter}; a proof is recalled in
Appendix~\ref{app:finite}.
In $\Gamma_n$ an exchange is only available at the cursor, so rotations must be paid for as well.
Appendix~\ref{app:lower} shows that a shortest word for $p^\ast$ separates the labels into two arcs
of sizes $a,b$, $a+b=n$, and exchanges exactly the pairs lying in a common arc. The exchange count
is therefore $\binom a2+\binom b2$, and when $a,b\ge2$ projecting the cursor walk to the two arcs
gives at least $ab$ rotations. The identity
\[
\binom a2+\binom b2+ab=\binom n2
\]
explains why the same constant appears in this metric.

The cases where one arc has at most one label are handled by a parity argument; see
Theorem~\ref{thm:lower}.

\paragraph{Upper bound.} Here a word of length at most $N$ has to be produced for \emph{every}
permutation. We choose an integer lift $d_i$ of the displacements of the cards, together with the
final cursor phase, minimizing the energy $\sum_i d_i^2$. Extended periodically, $F(i)=i+d_i$ is an
element of the affine symmetric group, and its inversion-length formula~\cite{bjorner-brenti}
gives the affine length $C(F)$. By Coxeter deletion~\cite{coxeter}, any LRX word realizing this lift
can be reduced to exactly $C(F)$ exchanges without changing its rotations. Hence, with
\[
\Delta=\sum_i|d_i|,\qquad D=N-C(F)-\Delta,
\]
it suffices to construct a word $w$ with
\[
\Rot(w)\le\Delta+D,\qquad\text{since then}\qquad |w|\le C(F)+\Delta+D=N .
\]
Energy minimization makes $d$ majorized~\cite{majorization} by
$\bigl(\tfrac{n-1}2,\tfrac{n-3}2,\dots,-\tfrac{n-1}2\bigr)$. The displacement $\Delta$ is related
to Spearman's footrule~\cite{diaconis-graham} and to permutation depth~\cite{depth}, and
characterizations of shallow cycles and involutions~\cite{berman-tenner} supply the finite
structures used in the contraction and capacity arguments.

The words are then built from explicit cursor routes, with a case analysis according to how the
load (the number of arrows $i\mapsto i+d_i$ crossing each edge of the circle) splits into
components. All cases are settled by uniform estimates except for one residual branch, which
analytic bounds confine to $n\le2759$ and finitely many parameters; these are cleared by an
exhaustive C++ certificate, which also covers $4\le n\le10$ by breadth-first search.

Precise statements of the standard results are cited at their points of use. The cursor
constructions, route estimates, and bounds for the finite enumeration are proved here.

\section{Setup and basic definitions}\label{sec:conv}

\paragraph{A cursor instead of shifts.} The shift $L$ moves all cards at once, which is hard to
follow. Instead, put the cards on a \emph{fixed} circle of $n$ places and mark one place with a
cursor. Then
\begin{itemize}
\item $L$ and $R$ move the cursor one place forward or back; the cards stay;
\item $X$ exchanges the cards at the cursor and at the next place.
\end{itemize}
Reading the circle from the cursor gives exactly the list of the original problem. In this model
rotations are walks of the cursor, and exchanges are the only moves that change the relative
position of the cards.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{trace4.pdf}
\caption{The word $XLLXRR$ in the cursor model ($n=4$). Red segment: the pair of places (cursor,
cursor$+1$); title: the list read from the cursor. Two exchanges and four cursor steps; the result
is $1032=p^\ast$.}
\end{figure}

\paragraph{Permutations and words.} The arrangement $(x_0,\dots,x_{n-1})$ is identified with the
permutation $p$, $p(i)=x_i$: it sends a \emph{place} $i$ to the \emph{label} standing there. Label $i$
stands at place $p^{-1}(i)$. A word $w=a_1a_2\cdots a_k$ in the letters $L,R,X$ is executed left to
right, and $\ev(w)$ is the arrangement obtained from $e$.

The graph is homogeneous: relabelling the cards is an automorphism, so the graph looks the same
from every vertex. Hence it suffices to consider paths from $e$:
\[
\diam\Gamma_n\le B\iff\text{for every }p\text{ there is a word }w\text{ with }\ev(w)=p,\ |w|\le B.
\]

\section{The lower bound}\label{sec:lower}

\begin{theorem}\label{thm:lower}
For $n\ge4$ every word taking $e$ to $p^\ast=(1,0,n-1,\dots,2)$ has at least $N$ letters. Hence
$\diam\Gamma_n\ge N$.
\end{theorem}

\begin{proof}
We give a sketch of the proof here, and provide details in Appendix~\ref{app:lower}. Take a shortest word $v$ from $e$ to $p^\ast$, with $q$ exchanges and
$\rho$ rotations. No pair of labels is exchanged twice: if two letters
exchange the same pair, both can be deleted by commuting the relabelling
of that pair through the intervening moves.

The target reverses the cyclic order of every triple. Thus each triple
contains an odd number of exchanged pairs. The resulting two-colour rule
is a special case of the balance theorem~\cite{harary-kabell,balance-proof}:
exchanged pairs are exactly pairs of the same colour. If the class sizes
are $a,b$, then $a+b=n$ and $q=\binom a2+\binom b2$.
The colour at every physical place is invariant. Two separated blocks of
one colour would contain labels that must be exchanged but can never
become adjacent. Hence each nonempty class occupies a single arc.

If a class is empty, $q=N$ suffices. If a class is a singleton,
$q=\binom{n-1}2$ and $\rho\ge q-1$, since a shortest word contains no $XX$.
Therefore $|v|\ge(n-1)(n-2)-1\ge N$ for $n\ge5$.
For $n=4$ this gives $|v|\ge5$; all three generators are odd and
$p^\ast$ is even, so the word length is even and at least $6=N$.

When $a,b\ge2$, the cursor projections proved in Appendix~\ref{app:lower}
give $\rho\ge\floor{a^2/2}+\floor{b^2/2}$.
If both sizes are odd, the endpoint reflection makes $\rho$ odd,
improving this bound by one. Consequently
$\rho\ge\floor{(a^2+b^2)/2}\ge ab$, and
\[
 |v|=q+\rho\ge\binom a2+\binom b2+ab=N.
\]
Appendix~\ref{app:lower} proves the exchange, colour, reflection, and
projection claims in full, including all endpoint cases.
\end{proof}

A word of length exactly $N$ reaching $p^\ast$ exists (for $n=4,5,6$: $XLLXRR$, $XLLXLXRXRR$,
$XLXRXLLLXLXRXRR$), so $d(e,p^\ast)=N$; this also follows from the upper bound.

\clearpage
\section{The upper bound: a complete constructive proof}\label{sec:tools}
For $4\le n\le10$ we use the exhaustive BFS in Section~\ref{sec:certificate}.
Throughout the construction below, $n\ge11$. The complete finite certificate
is in Appendix~\ref{app:code}.
Here $p$ denotes the parity of $n$, $q$ counts nontrivial cycles, and $p_i$
is the position of token $i$ in the target list. Put
\begin{longtable}{@{}p{.28\textwidth}p{.67\textwidth}@{}}
\toprule
Notation & Definition or role\\\midrule
$m,p,h$ & $n=2m+p$, $p\in\{0,1\}$, $h=\floor{(n-1)/2}$.\\
$Q,N$ & $Q=\floor{n^2/4}=m(m+p)$, $N=2Q-m=\binom n2$.\\
$F,d_i$ & $F(i)=i+d_i$ is the balanced periodic destination map.\\
$\Delta,C$ & $\Delta=\sum_i|d_i|$; $C$ is affine length~\eqref{eq:C}.\\
$f,q,\rk$ & $f=\#\{i:d_i=0\}$, $q$ counts nontrivial cycles; $\rk=n-f-q$.\\
$Z,\mathcal L$ & $Z=\Delta-C-\rk$, $\mathcal L=\sum_B(|B|-2)$.\\
$\eps,\delta,A$ & $\eps=Q-\Delta$, $\delta=Q-m-C$, $A=2\eps+p-f$.\\
$D$ & $D=N-C-\Delta=\delta+\eps$, the available rotation excess.\\
\bottomrule
\end{longtable}
Packet and gap parameters ($r,k,b_i,w_i,U,S,K$) are defined where used.
The head coordinate $H$ in Section~\ref{sec:buffer} is local to that
construction; later $H$ denotes a displacement deficit.
It suffices to construct a word with at most $\Delta+D$ rotations:
after deleting redundant exchanges, its length is at most $C+\Delta+D=N$.
We call an estimate paid when its excess $\Rot-\Delta$ is at most $D$.
Every route below allows arbitrary initial and final physical cursors.
Only the cursor of each individual service procedure is closed.
Connected load is settled in Section~\ref{sec:connected}. A zero edge permits
a finite cut in Section~\ref{sec:bridges}. We then settle small invariant blocks
and a large shallow packet before separating the two-component case
(Section~\ref{sec:two}) from the remaining case
(Sections~\ref{sec:many}--\ref{sec:certificate}).

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth,height=.48\textheight,keepaspectratio]{proof_map_en.pdf}
\caption{Dependencies in the upper proof. The connected and finite-load
branches cover all lifts; within the latter, the final case uses the bounded certificate.}
\label{fig:proof-map}
\end{figure}

\subsection{Choosing a lift and its affine invariants}\label{sec:lift}
\subsubsection{Minimization over the final phase}
If token $i$ has position $p_i$ in the target list, its final physical
position at cursor $c$ is $p_i+c\pmod n$. Choose integers $d_i$ with
\begin{equation}\label{eq:lift}
 \sum_i d_i=0,\qquad i+d_i\equiv p_i+c\pmod n.
\end{equation}
Such a lift exists: take $c=0$ and $d_i=p_i-i$. Minimize the nonnegative
integer energy $\mathcal E(d)=\sum_i d_i^2$ over all lifts and phases.
Extend $d_i$ periodically and put $F(i)=i+d_i$ on $\Z$.
Distinct residues of $F(i)$ give a bijection with $F(i+n)=F(i)+n$;
balance places it in the affine symmetric group. Its standard length is
\cite[Proposition~3.1]{bjorner-brenti}
\begin{equation}\label{eq:C}
 C(F)=\sum_{0\le i<j<n}
 \left|\floor*{\frac{F(j)-F(i)}n}\right|.
\end{equation}
This counts affine inversion orbits and is the minimum number of periodic
adjacent exchanges. Appendix~\ref{app:affine} checks our indexing convention.

\begin{lemma}\label{lem:lorenz}
If $P_j(d)$ is the sum of the $j$ largest coordinates, the chosen lift satisfies
\begin{equation}\label{eq:lorenz}
 P_j(d)\le \frac{j(n-j)}2\quad(1\le j<n).
\end{equation}
In particular, $|d_i|\le h<n/2$.
\end{lemma}
\begin{proof}
For a set $S$ of $j$ indices put $d'_i=d_i+j-n\ind{i\in S}$.
The sum remains zero and the phase becomes $c+j$. Expanding squares gives
\[
 \mathcal E(d')-\mathcal E(d)
 =n\Bigl(j(n-j)-2\sum_{i\in S}d_i\Bigr)\ge0.
\]
Choose $S$ with largest sum. The cases $j=1,n-1$, together with balance,
give strict shortness.
\end{proof}
Condition~\eqref{eq:lorenz} is ordinary majorization
$d\prec((n-1)/2,(n-3)/2,\ldots,-(n-1)/2)$
\cite[Section~3, Theorem~7]{majorization}. Appendix~\ref{app:majorization}
retains the notation and the full energy expansion.

We call a lift satisfying~\eqref{eq:lorenz} \emph{original}.
Auxiliary maps need not satisfy this condition. The chosen arrow of $i$
is the directed arc of length $|d_i|$ from $i$ to $i+d_i$.
The load of an edge counts arrows crossing it in either direction.
The winding of a cycle $B$ is $w_B=n^{-1}\sum_{i\in B}d_i\in\Z$.
A position is active if $d_i\ne0$. A port is a cursor position $a$,
identified with the edge between $a$ and $a+1$; the ports incident to
vertex $v$ are $v-1,v$. For a cluster $\mathcal B$, its positive
service ports are
\[
 \mathcal E_{\mathcal B}=\{a:\{a,a+1\}\cap\supp\mathcal B\ne\varnothing,
                      \ \lambda_{\mathcal B}(a)>0\}.
\]
A positive packet port below always means a port in $\mathcal E_{\mathcal P}$.
This incidence condition is needed to apply the service lemma.
Load components are the components of positive edges; isolated unloaded
vertices are not counted. For a balanced cluster, its signed edge flux
(the number of clockwise crossings minus counterclockwise crossings) is
constant: at each vertex one incoming and one outgoing arrow cancel.
Summing over the $n$ edges shows that this constant is $\sum_i d_i/n=0$.
Thus its load $\lambda(a)$ is even on every edge. Also
\[
 \Delta=\sum_{a=0}^{n-1}\lambda(a),
\]
since an arrow of length $|d_i|$ contributes to exactly $|d_i|$ edges.
A half-load means $\lambda(a)/2$; a half-peak is its maximum.
A lift is finite if it preserves some window of $n$ consecutive integer
positions; its inversion number is then the ordinary one in that window.

\subsubsection{Deleting redundant exchanges}
Periodic adjacent transpositions form a Coxeter system
\cite[Proposition~3.3]{bjorner-brenti}. By the deletion property
\cite[Proposition~1.4.7]{coxeter}, pairs of $X$ letters can be deleted from
any word with lift $F$ until exactly $C(F)$ exchanges remain.
Every $L,R$ letter and the lifted endpoint are preserved: the location
of a remaining exchange depends only on the rotations already traversed.
Appendix~\ref{app:affine} gives the application and its trajectory interpretation.

\subsubsection{Sorting across fixed intervals and the defect}
For a finite permutation $\pi$ on $b$ positions put
\[
 I(\pi)=\#\{(i,j):0\le i<j<b,\ \pi(i)>\pi(j)\}.
\]
Its reflection length is $\rk(\pi)=b-\#\{\text{all cycles of }\pi\}$,
the standard length in arbitrary transpositions
\cite[Section~2]{diaconis-graham}; its proof is retained in
Appendix~\ref{app:finite}. For the residue permutation of a lift this is
$n-f-q$. If the lift preserves a common finite window,~\eqref{eq:C}
is the ordinary inversion number in that window.

Choose consecutive active positions $u,v$ whose residual displacements
are $a>0$ and $-b<0$; all intermediate positions are fixed. If their
chosen arc has length $\ell$, then $a,b\ge\ell$: a shorter displacement
would have a destination already occupied by a fixed intermediate token.
The palindrome of adjacent exchanges on edges
$u,\ldots,v-1,v-2,\ldots,u$ exchanges the endpoints and restores the
intermediate tokens. The new residuals are $\ell-b,a-\ell$.
Every exchange is a descent: the destinations of the moving tokens
lie on opposite sides of the fixed intermediate destinations. Hence
\begin{equation}\label{eq:macro}
 \Delta_{\rm old}-\Delta_{\rm new}=2\ell,
 \qquad C_{\rm old}-C_{\rm new}=2\ell-1.
\end{equation}
Active positions only disappear; a token keeps its sign until its residual
vanishes, and $\ell\le h$. Balance supplies another such pair until the
identity is reached. If there are $M$ endpoint transpositions, then
\begin{equation}\label{eq:depth}
 M=\Delta-C,\quad M\ge n-f-q,\quad M\equiv n-f-q\pmod2.
\end{equation}
The last two assertions are the usual reflection length and parity of a
product of transpositions. Thus $Z\ge0$ and $Z$ is even. On the finite
line the same proof needs no half-circle restriction. There
$\Delta$ is Spearman's footrule (total displacement), and
$\Delta=2\operatorname{dp}$ identifies it with twice the depth
\cite[Theorem~1.1, Remark~1.2]{depth}.
The inequality $I+\rk\le\Delta$ is the Diaconis--Graham inequality
\cite[Theorem~2]{diaconis-graham}. We have proved the affine version needed here.

\begin{lemma}\label{lem:reserves}
For an original lift,
\begin{equation}\label{eq:reserves}
 \eps\ge0,\quad 4\eps\ge f^2-p,\quad A\ge0,\quad
 D=m-q+Z+A,\quad 2\delta=\mathcal L+2Z+A,
\end{equation}
where $\mathcal L=\sum_B(|B|-2)$ over nontrivial cycles.
Also $\Delta$ is even, $\eps\equiv Q\pmod2$, and $\eps\ge f-1$.
\end{lemma}
\begin{proof}
If the sign counts are $a,b$, with $a+b=n-f$,~\eqref{eq:lorenz} gives
$\Delta\le\min(a(n-a),b(n-b))\le(n^2-f^2)/4$.
This proves the first two bounds. For $f\ge2$,
$2\eps\ge(f^2-p)/2\ge f-p$; for $f=0$, $A=2\eps+p\ge0$;
for $f=1,p=0$, integrality gives $\eps\ge1$. Thus $A\ge0$.
Substitute $\mathcal L=n-f-2q$ to get the identities.
Balance makes $\Delta$ twice the positive sum. Finally,
$f^2-p\ge4(f-1)$ for $f\ge3$; the cases $f=0,1,2$ follow directly
using integrality.
\end{proof}

\subsection{Original root packets}\label{sec:packets}
For a nontrivial cycle $B$, the union $E_B$ of its arrows is a connected
proper arc or the whole circle. For distinct nontrivial cycles put
$B\to C$ when $E_B$ contains a vertex of $C$. That vertex is strictly
inside an arrow of $B$, since the cycle supports are disjoint.
These arrows define the passage graph on nontrivial cycles.
A cycle reaches itself by the empty path. A source strongly connected
component has no incoming edge from another strongly connected component;
we call it a root packet when it is the source in Lemma~\ref{lem:source}.

\begin{lemma}\label{lem:source}
Each positive-load component has a unique source strongly connected
component $\mathcal P$ in the passage graph. Every cycle in it reaches
all other cycles of the load component. Cycles outside $\mathcal P$
lie in invariant open gaps of its support. If the original load is
connected, the packet is balanced.
\end{lemma}
\begin{proof}
If $E_B$ meets $E_C$ without being contained in it, then $B\to C$:
inspect the endpoints of proper arcs; a full circle contains all vertices.
Proper arcs have distinct endpoints because cycle supports are disjoint.
Choose an inclusion-maximal arc. If it does not reach everything, some
intersecting pair $E_B,E_C$ has $B$ reached and $C$ unreached. Necessarily
$E_B\subset E_C$. Along a path from the chosen maximal arc to $B$,
the first entry into an arc contained in $E_C$ gives a passage from the
preceding cycle to $C$, a contradiction. Thus some cycle reaches all,
and the source strongly connected component is unique.

An outside cycle cannot pass through a packet vertex, since that would
give reverse reachability. Its arrows and vertices therefore lie in a
single open gap of the packet support; its winding is zero. With
connected load, all nonzero windings belong to the packet: such a cycle
covers the circle and passes through every other cycle. The windings of
the whole lift sum to zero, so the packet is balanced.
\end{proof}

Let the packet have $r$ active vertices and $k$ cycles. The quantities
$\Delta_{\mathcal P},C_{\mathcal P},Z_{\mathcal P}$ refer to the map
retaining the packet and fixing its complement. Its internal gaps have
sizes $b_i$ and constant even packet loads $w_i\ge2$.
When the entire positive load is connected and the packet does not cover
the circle, its external gap contains only fixed positions:
an active cycle there would form a separate load component. Denote their
number by $e$; otherwise put $e=0$. An arrow crossing an internal gap
has length at least $b_i+1$, so
\begin{equation}\label{eq:gapcap}
 b_i\le h-1=m+p-2.
\end{equation}

\begin{lemma}\label{lem:packetdefect}
For connected original load,
\begin{equation}\label{eq:packetreserve}
 Z_{\mathcal P}\ge k-1,\quad Z\ge Z_{\mathcal P},\quad
 \delta\ge\ceil{r/2}+Z_{\mathcal P}-k\ge\ceil{r/2}-1.
\end{equation}
For a finite packet, the stronger bound $Z_{\mathcal P}\ge2(k-1)$ holds.
\end{lemma}
\begin{proof}
Apply~\eqref{eq:macro} to the packet alone. Its event graph has the initial
active packet positions as vertices and one undirected edge $\{u,v\}$ for
each endpoint transposition; repeated events are counted with multiplicity.
The chords of this graph do not cross: no active vertex is inside the arc of an event, and the
endpoints of later events are already active at that time. Different
graph components form a noncrossing circular partition. Each original
cycle lies in a graph component: the product of the endpoint
transpositions preserves every graph component. Moreover, the residual
displacement of a token never changes sign in~\eqref{eq:macro}.
Its successive event arcs therefore cover its original arrow monotonically.

If an original arrow from one graph component passes a vertex of another,
noncrossing places the whole second component in an open gap between
consecutive vertices of the first. The monotone event path covering that
arrow contains an event crossing the entire gap; otherwise it would have
an endpoint inside the gap belonging to the first component.
That event has length at most $h$, so the gap has width at most $h<n/2$.
The shortest arrows of the second component stay inside it, since their
endpoints lie in this arc. By noncrossing, subsequently reached components also stay
there, so return to the first component is impossible. On the line the
same assertion follows from nested intervals without the bound $h$.
Thus no directed path through distinct graph components can return to
the first one. A strongly connected component of cycles lies in one event
graph component. For a packet the event graph is connected, hence
$M_{\mathcal P}\ge r-1$. Equation~\eqref{eq:depth} gives
$Z_{\mathcal P}=M_{\mathcal P}-r+k\ge k-1$.

Inversions are additive between the packet and its invariant gaps:
outside destinations are outside each gap and all its periodic copies,
so permuting inside destinations preserves every outside comparison.
Displacement and reflection length are additive too. Thus
$Z=Z_{\mathcal P}+\sum_i Z_i\ge Z_{\mathcal P}$.
Using $\mathcal L\ge r-2k$ in~\eqref{eq:reserves} proves the bound on $\delta$.

For the stronger finite bound, read the events backwards. Each edge that
first connects two graph components merges two cycles of the current
product. There are at least $r-1$ such merges. If $M_+,M_-$ count merges
and splits, $M_+-M_-=r-k$, whence $M_-\ge k-1$ and
$Z_{\mathcal P}=M_++M_--r+k=2M_-\ge2(k-1)$.
\end{proof}

\subsection{Exact words using a shared logical buffer}\label{sec:buffer}
\begin{lemma}\label{lem:service}
Choose a nontrivial root cycle and a vertex $v$ on it. Suppose that
a balanced cluster contains the root cycle and every one of its cycles
is reachable from it in the passage graph induced by the cluster,
and every chosen arrow has length less than $n$. At either port $a=v-1,v$
there is an exact word whose integer cursor closes,
with rotation count
\begin{equation}\label{eq:service}
 \Rot=\Delta_{\rm cluster}-\Lambda_{\rm cluster}(a).
\end{equation}
Here $\Lambda_{\rm cluster}(a)$ is the total load of the cluster's chosen
arrows at edge $a$. After redundant exchanges are deleted, $C$ letters $X$ remain.
\end{lemma}
\begin{proof}
For a right port translate the root vertex to $0$. Put
$M=n-1$, $F_0(x)=x-\ceil{x/n}$, and
$\tau_i=F_0(i+d_i)-F_0(i)$. Token $0$ goes into a logical buffer;
the other tokens occupy classes $y_i=F_0(i)$ modulo $M$.
The head has integer coordinate $H=0$. The lifted physical positions of
a passive token and the buffer token are, respectively,
\begin{equation}\label{eq:buffercoords}
 P_H(y)=y+1-\ceil*{\frac{H-y}{M}},\qquad
 B_H(y)=H+n\frac{y-H}{M}.
\end{equation}
For the buffer, $y\equiv H\pmod M$. At $H=0$ these are the initial positions.

The macro $U=XL$ increases both $H$ and the buffer coordinate by one;
$V=RX$ decreases both by one; $X$ exchanges the buffer and the token in
class $H\pmod M$, without changing their $y$ coordinates. Substitution
in~\eqref{eq:buffercoords} checks all three operations, including crossings
of multiples of $n$.

Follow each cycle in destination order. Move each buffer token by
$\tau_i$ using $U,V$, then transfer the buffer to the next token by $X$.
The root procedure is open: omit the initial and final $X$. For a child
cycle, include an initial $X$ and a final $X$ restoring the incoming
buffer. Without recursive insertions, a child of winding $w$ adds exactly
$\tau_i$ to its tokens, leaves all other $y$ coordinates unchanged,
and shifts $H$ by $Mw$.
Indeed $\sum_{i\in B}\tau_i=Mw_B$ follows by telescoping around the
cycle and using $F_0(x+n)=F_0(x)+M$. With insertions, the same statements
hold for the entire served subtree, with $w$ replaced by the sum of its
cycle windings. This follows by induction on the number of inserted cycles;
each insertion restores the incoming logical buffer and changes no other
coordinates outside its own subtree.

Before each macro, recursively start an unstarted cluster cycle whose
passive token is at the head, if there is one. Mark it as started before
recursing, so the finite recursion terminates. An arrow passing strictly
through a passive vertex guarantees an encounter: $F_0$ preserves their
order and the head visits every intermediate integer coordinate.
The only collapsed pair is $0,1$ modulo $n$. A negatively directed arrow
ending at $0$ could encounter vertex $1$ only at its final head class.
That class is already checked before the first root macro. If the root
has no macro before its first transfer, then $\tau_0=0$, hence $d_0=1$,
and vertex $1$ belongs to the root cycle itself. Thus this exception
cannot leave a different cycle unstarted.
An insertion shifts $H$ by a multiple of $M$, so the parent's remaining
head classes are preserved. If a reachable cycle remained unstarted,
the first unstarted cycle on a directed path from the root would have
been encountered by its served predecessor. Hence every cluster cycle is served.

At the end $y_i=F_0(i+d_i)$ and $H=M\sum w=0$. The final root token
has target residue $0$ and remains in the buffer.
Equation~\eqref{eq:buffercoords} gives exactly $i+d_i$, including winding.
The number of $U,V$ macros is $\sum_i|\tau_i|$. The contraction $F_0$
removes one step precisely from arrows crossing the chosen edge; each
arrow crosses at most one copy of that edge. This proves~\eqref{eq:service}.
Reflection gives the left-port version.
\end{proof}

\paragraph{Example of the service.}
Let $F(0)=1$, $F(1)=2$, $F(2)=0$, fixing all other positions,
and choose root vertex $0$ and port $0$. Then
$(\tau_0,\tau_1,\tau_2)=(0,1,-1)$, $\Delta=4$ and $\Lambda(0)=2$.
The procedure gives $XUXV=XXLXRX$. Deleting the initial $XX$ leaves
$LXRX$, which sends tokens $0,1,2$ to positions $1,2,0$ and restores
cursor $0$. Its two rotations equal $4-2$, and its two exchanges equal $C=2$.

\paragraph{Example with opposite windings.}
Let $n=12$, with $d_i=2$ for even $i$ and $d_i=-2$ for odd $i$.
The cycles $(0,2,4,6,8,10)$ and $(1,11,9,7,5,3)$ have windings $1,-1$.
Take root vertex and port $0$. The odd cycle is inserted at the first
head encounter. It restores logical buffer token $0$ with $y_0=0$,
but changes $H$ from $0$ to $-11$. Its physical position is then
$B_{-11}(0)=1$, so this child procedure does not close physically.
The even cycle contributes the remaining $11$ head steps and the full
service ends at $H=0$, with every token at $i+d_i$.
Here $\Delta=24$, $\Lambda(0)=2$, $C=12$. After deletion one possible word is
\[
 X(RRX)^5RX(LLX)^5L,
\]
with $22$ rotations and $12$ exchanges. Figure~\ref{fig:buffer-winding}
shows the head positions during this service.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{buffer_winding_en.pdf}
\caption{The $n=12$ service with two opposite windings. A child restores
the logical buffer before the balanced full service closes the physical cursor.}
\label{fig:buffer-winding}
\end{figure}

A child procedure with nonzero winding need not close physically on its
own. The proof maintains a shared logical buffer. Only completed balanced
maps with disjoint supports may be reordered. In particular, finite
filling cycles can be served separately on an outside tour. The packet
and all cycles left over are served together: an arrow of some packet
cycle passes directly through each remaining cycle.

\paragraph{From a walk to a word.}
For a balanced cluster whose root packet reaches every cycle, choose
a physical walk $\gamma$ from the initial cursor to the final one,
visiting a packet port. At a visited incident port, one may serve a
finite filling cycle separately; the root service then contains the packet
and every filling not served separately. These clusters are disjoint
and balanced, and each service restores its cursor. Therefore insertions
preserve the walk and give
\[
 \Rot\le\Delta+|\gamma|
 -\lambda_{\mathcal P}(a_{\mathcal P})
 -\sum_{B\in\mathcal S}\lambda_B(a_B),
\]
where $\mathcal S$ is the set of separately served cycles and all selected
ports lie on $\gamma$. The root may be any packet cycle incident to its
selected port, since every packet cycle reaches the whole component.
Each service realizes its own destination map and fixes the other tokens,
so composing the services gives the required map. This is the pricing rule
used in all route estimates below.

\subsection{A quadratic estimate for a filling}\label{sec:quadratic}
For finite permutations, the classical bound is
$\Delta\le2\floor{b^2/4}$~\cite[Proposition~3.2]{depth}.
We need the following refinement with a prescribed fixed-point count.
\begin{lemma}[Finite capacity]\label{lem:finiteenergy}
If a permutation $\pi$ on $b$ positions has $f$ fixed points and
$l_0=\floor{(b-f)/2}$, then
\[
 \Delta(\pi)\le2l_0(b-l_0)\le(b^2-f^2)/2.
\]
\end{lemma}
\begin{proof}
Let the smaller sign count be $z\le l_0$. The sum of its arrow lengths
is at most the sum of the $z$ largest positions minus the sum of the
$z$ smallest, namely $z(b-z)$. Balance doubles this sum, and $z(b-z)$
is increasing on $[0,b/2]$.
\end{proof}

For a filling, locally number its vertices $1,\ldots,b$ and its ports
$0,\ldots,b$: port $j$ is the edge between $j$ and $j+1$.
Ports $0,b$ are incident to the two packet boundary vertices outside the
filling, and the filling itself has zero load at those ports.
Let $\pi$ be the filling permutation. For each nontrivial cycle $B$, let $\lambda_B$ be its load
and $\mathcal E_B$ its positive incident ports. Define
\begin{align*}
 L(y)&=\sum_B\max\bigl(\{\lambda_B(a):a\in\mathcal E_B, a\le y\}\cup\{0\}\bigr),\\
 R(x)&=\sum_B\max\bigl(\{\lambda_B(a):a\in\mathcal E_B, a\ge x\}\cup\{0\}\bigr),\\
 K(\pi)&=\max_{0\le x\le y\le b}
 \min\{x+y-L(y),\ 2b-x-y-R(x)\},
\end{align*}
where $x,y$ are integers. The two visited parts cover all filling ports.
If the filling has $q_0$ nontrivial cycles, then
\begin{equation}\label{eq:Kcount}
 0\le K(\pi)\le b-q_0.
\end{equation}
For the upper bound average the two expressions: the sum of the two
available maxima of each cycle is at least two. For the lower bound
take $x=y=0$: $L(0)=0$ and the sum of individual cycle peaks is at most $b$.

\begin{lemma}\label{lem:quadratic}
Every finite filling satisfies
\begin{equation}\label{eq:quadratic}
 2\Delta(\pi)+K(\pi)^2\le b^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $a_j$ be half the total load at cut $j$.
Then $a_0=a_b=0$, $a_j\ge0$, $|a_{j+1}-a_j|\le1$, and
$\Delta=2\sum_{j=1}^{b-1}a_j$. Its linear interpolation $a(t)$ is
nonnegative, 1-Lipschitz, and has integral $\Delta/2$.
A cycle's load changes only at its incident ports. Hence
$2a(t)\le L(y)$ for $t\le y$, and $2a(t)\le R(x)$ for $t\ge x$.

Choose a pair attaining $K$ and reflect so that $x+y\le b$. Put
$k=K/2$, $u=(x+y-K)/2$, $v=(2b-x-y-K)/2$.
Then $0\le u\le v$, $b=u+v+2k$, and $z=(x+y)/2=u+k$.
The zero endpoints and the Lipschitz bound give
\[
 a(t)\le\min(t,u)\quad(0\le t\le z),\qquad
 a(z+t)\le\min(u+t,v,v+k-t)\quad(0\le t\le v+k).
\]
Writing $A=v-u$, the sum of these two upper integrals is
\[
 \begin{cases}
 uv+k(u+v),&A\le k,\\
 (u+v)^2/4+k(u+v)-k(2A-k)/4,&A\ge k.
 \end{cases}
\]
Indeed the left integral is $u^2/2+uk$. The constraint $u+t$
subtracts $A^2/2$ from the right integral $v^2/2+vk$ if $A\le k$,
and $A^2/4+Ak/2-k^2/4$ if $A\ge k$.
Both expressions are at most
$(u+v)^2/4+k(u+v)=(b^2-K^2)/4$, proving~\eqref{eq:quadratic}.
The case $b=0$ is immediate.
\end{proof}

\subsection{The entire connected case}\label{sec:connected}
Assume the positive load of the original lift is connected.
Write $r=2l+\eta$, $\eta\in\{0,1\}$ for the packet support size,
$k$ for its cycle count, and $s=n-r=\sum b_i+e$.

\subsubsection{Full tours and the external arc}
If both complementary arcs between the two cursors meet positive packet
ports, their lengths sum to $n$. The sum of the two root discounts is at
least four, and each outside cycle contributes at least two.
Taking the shorter complete tour gives
\begin{equation}\label{eq:connected-arcs}
 \Rot-\Delta\le m-(q-k)-2\le D,
\end{equation}
where the last inequality uses $Z\ge k-1$ and $A\ge0$.

Otherwise the cursors lie in one gap between ports. For an internal gap,
the walks $x\to0\to y$ and $x\to b\to y$, serving visited filling cycles
separately, give
\begin{equation}\label{eq:internalroute}
 \Rot-\Delta\le K_i-w_i,\qquad w_i\ge2.
\end{equation}
For an external gap of $e$ fixed positions, the boundary positive ports
are $e+2$ edges apart and have load two. The excess is at most $e$.

We pay for it by $D\ge f\ge e$. To prove this in the connected case,
use~\eqref{eq:reserves} to obtain
\[
 D-f\ge\mathcal L/2+Z+f(f-3)/2.
\]
This suffices for $f=0$ or $f\ge3$. For $f=1,2$, integrality leaves only
$\mathcal L=Z=0$. All cycles are then transpositions, whose chords do not
alternate: the event graph has minimum size and its components are
exactly those pairs. Connected load therefore has an outer pair enclosing
all $n-f$ active vertices, of length at least $n-f-1$.
For $n\ge5$ and even $n-f$ this exceeds $h$. The remaining case
$n=4,f=2$ is one adjacent pair, with $C=1$, $\Delta=2$, $D=3\ge f$.

\subsubsection{Joint displacement and the complement of a gap}
Put
\[
 G=\floor*{(s+\eta)^2/4},\quad
 H=l(n-l)-\Delta_{\mathcal P},\quad
 S_2=\sum_i b_i^2,\quad T=S_2-2G-2H.
\]
We have $H\ge0$: averaging the coordinates of each discarded zero-winding
cycle to zero preserves~\eqref{eq:lorenz}, since $P_j$ is convex.
The remaining balanced core has smaller sign count at most $l$, hence
$\Delta_{\mathcal P}\le l(n-l)$. Also $Q-G=l(n-l)$.
Apply Lemma~\ref{lem:quadratic} to one filling and $2\Delta_j\le b_j^2$
to the others to get
\begin{equation}\label{eq:localenergy}
 K_i^2\le T+2\eps.
\end{equation}

If every $b_i\le s/2$, then $S_2\le s^2/2$ and $2T\le1$.
Otherwise there is a unique $b>s/2$. Let $c$ be the sum of the other
internal lengths, $t=b-c-e=2b-s>0$, and $u=t-\eta$.
Using $S_2\le b^2+c^2$ and $4G=(s+\eta)^2-p$ gives
\begin{equation}\label{eq:dominant}
 2T\le u^2+p-2\eta-4H.
\end{equation}
The discarded terms are $-4\eta(c+e)-4ce-2e^2\le0$.

The core occupies $n-b$ consecutive positions in the complement of the
gap. Represent its residue permutation in this finite interval, retaining
the physical distances. Original arrows are shortest, so their lengths
are at most the corresponding finite lengths. A permutation on $L$
positions with $r=2l+\eta$ active vertices has displacement at most
$2l(L-l)$: the smaller sign count $z$ is at most $l$, its length sum
is at most $z(L-z)$, and this increases up to $L/2$. Consequently
\begin{equation}\label{eq:complement}
 \Delta_{\mathcal P}\le2l(n-b-l),\qquad H\ge l(u-l).
\end{equation}
No original majorization is assumed for this finite map.
The inequalities $b\le n/2$ and $t\ge1$ give $0\le u\le2l$.
Together with $H\ge0$,~\eqref{eq:dominant}--\eqref{eq:complement} imply
\begin{equation}\label{eq:Tcap}
 2T\le\min\{u^2,(2l-u)^2\}+p-2\eta\le l^2+1.
\end{equation}
This bound also holds in the nondominant case.

If~\eqref{eq:internalroute} is not paid, then
$K_i-w_i>\delta+\eps$. Equation~\eqref{eq:packetreserve} and integrality
give $K_i\ge l+\eps+2$. But~\eqref{eq:localenergy} then implies
\[
 T\ge(l+\eps+2)^2-2\eps
   =(l+2)^2+\eps(2l+\eps+2)>(l^2+1)/2,
\]
a contradiction. Every internal gap is paid. Together with the external
case and~\eqref{eq:connected-arcs}, this proves the following.
\begin{theorem}\label{thm:connected}
Every original lift with connected positive load admits an exact LRX word
of length at most $N$ for any two physical cursors. A common finite cut
and zero individual windings are not required.
\end{theorem}

\subsection{Joining components and transferring a word}\label{sec:bridges}
Suppose positive load has $\rho\ge2$ components. No cycle has nonzero
winding, since it would cover the circle. Cut at a zero edge to get finite
invariant intervals. The size of a component counts positions from its
first through its last vertex, including any internal fixed positions.
Call a component small if its size is at most $\ceil{n/2}$ and large otherwise;
at most one component can be large. Choose a packet in each component by Lemma~\ref{lem:source}.
If their union has $r$ vertices and $k$ cycles, then
$Z_{\mathcal P}\ge k-\rho$, $\delta\ge r/2-\rho$, and $r\ge2\rho$.

\subsubsection{Bridges between components}
Let $g_1,\ldots,g_\rho\ge1$ be the zero separator widths in edges;
their internal vertices are fixed. Leave a widest separator $g_*$ as
the window cut and join across the others. Put
$B=\sum_jg_j-g_*\le f+\rho-1$.
For one join let $u$ be the rightmost vertex of the left component and
$v$ the leftmost vertex of the next, with $g=v-u$. Their incoming arrows
have origins ordered $a<u<v<b$. Exchange target values $u,v$.
Both lengths increase by $g$. There are $g-1$ fixed positions between
$u$ and $v$, so inversions increase by $2g-1$. Two cycles merge, and
load increases by two exactly on the bridge.

All old passages persist because the changed arrows only lengthen.
The cycles containing extreme vertices belong to their packets: an
outside cycle lies strictly in a packet gap and cannot contain a
component endpoint. After all joins the original packets form one
reachable packet. The resulting map $G$ satisfies
\begin{equation}\label{eq:bridgechange}
 \Delta(G)=\Delta+2B,\qquad C(G)=C+2B-\rho+1.
\end{equation}
Its arrows lie in one finite window and have length less than $n$.
We do not use~\eqref{eq:lorenz} for $G$.

\subsubsection{Deleting comparisons by rank order}
For a finite permutation $q$ put
$\mathcal R_q(i,t)=\#\{j\le i:q(j)>t\}$ for $0\le i,t<n$,
and $\mathcal R_q(-1,t)=0$.
Write $p\preceq q$ if every rank number for $p$ is at most the corresponding
one for $q$. This is the strong Bruhat order
\cite[Theorem~2.1.5]{coxeter}. An increasing target exchange raises rank
numbers on a rectangle and preserves the others; hence $F\preceq G$.
Reversing an invariant interval also gives an upper map: repeatedly
exchange adjacent increasing values until they are in decreasing order.
Each exchange raises the rank numbers.

\begin{lemma}\label{lem:bruhat}
Every reduced adjacent sorting word for $G$ sorts $F$ if its comparisons
are performed and already ordered pairs are skipped. Exactly $C(F)$
exchanges remain. All cursor movements and both cursor endpoints are preserved.
\end{lemma}
This follows from the lifting property of Bruhat order
\cite[Proposition~2.2.7]{coxeter}, with the rank criterion
\cite[Theorem~2.1.5]{coxeter}. Appendix~\ref{app:bruhat} retains the inductive
rank proof.

A destination map $G$ corresponds to the physical list $G^{-1}$.
Inversion preserves Bruhat order~\cite[Corollary~2.2.5]{coxeter}, so
$F^{-1}\preceq G^{-1}$. Apply the comparison statement to these two lists
in the fixed window. For a word generating the map, first read it backwards as a sorting
word, delete comparisons, and reverse again. Thus the original cursor
endpoints are preserved. Every service exchange for a finite map lies
inside the window: all child windings in Lemma~\ref{lem:service} are zero,
$H$ is restored, and the head stays in the contracted interval of the
arrows. If the extreme physical vertices are $a,z$, the service cursor
stays between $a$ and $z-1$. Thus transfer preserves the exact integer lift.

\subsubsection{The general route estimates}
Let $2U$ be the largest individual peak of an original packet.
For each filling cycle $C$, write its peak as $2U_C$ and put
$S=\sum_{C\text{ outside packets}}U_C$.
The joined packet has peak $2U$: new bridges have load two and old
interval loads are unchanged. For complementary arcs both meeting the
packet, the sum of available root peaks is at least $2U+2$;
for each filling it is at least $2U_C$.
Using~\eqref{eq:bridgechange}, service, and transfer gives
\begin{equation}\label{eq:peakroute}
 \Rot-\Delta\le 2B+m-U-S-1.
\end{equation}
For the other cursor positions, the excess bounds are
\begin{equation}\label{eq:otherroutes}
 2B+K_i-w_i,\qquad 2B+g_j-3,\qquad 2B+g_*-1
\end{equation}
for an old internal gap, a new bridge, and the external arc, respectively.
A bridge has $g_j-1$ fixed internal positions, so $K=g_j-1$, while its
root load is two. The external arc has $g_*-1$ fixed positions.
These observations account for every constant in the formulas.

Define the unpaid excess of the two-arc estimate by
\begin{equation}\label{eq:Pdef}
 P=2B+m-U-S-1-\delta-\eps.
\end{equation}
If $q_{\rm out}$ counts filling cycles, then $S\ge q_{\rm out}$,
$Z\ge k-\rho$, and~\eqref{eq:reserves} gives
\begin{equation}\label{eq:Pcoarse}
 P\le2B+\rho-U-1-A.
\end{equation}

\subsection{Finite inversion and structural lemmas}\label{sec:finitelemmas}
\subsubsection{Deficit from reversal}
\begin{lemma}\label{lem:triangle}
For a permutation $\pi$ on $b$ positions, with $\gamma=\binom b2-I(\pi)$,
\[
 K(K-1)\le2\gamma,\qquad K\le\gamma+1.
\]
\end{lemma}
\begin{proof}
Let $S_0$ be the sum of individual half-peaks. Then $2S_0\le b-f$.
The choice $x=0,y=b$ gives $K\ge b-2S_0\ge f$.
By~\eqref{eq:depth}, $\Delta-I\ge\rk(\pi)\ge(b-f)/2\ge(b-K)/2$.
Together with~\eqref{eq:quadratic}, this yields
$2I\le b^2-K^2-b+K$, the first inequality. For $\gamma=0$ it gives
$K\le1$; for $\gamma\ge1$, a value $K\ge\gamma+2$ would contradict it.
\end{proof}

\begin{lemma}\label{lem:invcap}
A balanced strictly short lift $T$ satisfies $C(T)\le Q-m$.
If $T$ retains the original packets and reverses their internal gaps,
and, when needed, the entire external interval of a large component,
then a component of size greater than $\ceil{n/2}$ implies $C(T)\le Q-m-1$.
\end{lemma}
\begin{proof}
Put $g(i)=T(i)+h$ and $\sigma(i)=g(i)\bmod n\in[0,n)$.
Since $i\le g(i)\le i+2h<i+n$, we have $g(i)=\sigma(i)+n$ exactly
when $\sigma(i)<i$. There are $h$ such positions, since
$\sum_i(g(i)-i)=hn$. Put
$\operatorname{dep}=\sum_{\sigma(i)<i}(i-\sigma(i))$.
Splitting pairs according to this set and its complement gives
\begin{equation}\label{eq:shiftinv}
 C(T)=h(n-h)+I(\sigma)-2\operatorname{dep}.
\end{equation}
Indeed there are no inversions with left position in the set and right
position outside it. The number of inversions of the opposite type is
$\operatorname{dep}$: summing the difference between left and right
inversion counts, which is $i-\sigma(i)$, cancels internal pairs.
For each cross pair the affine contribution complements the finite one
to one, proving~\eqref{eq:shiftinv}.
By~\eqref{eq:depth}, $2\operatorname{dep}-I(\sigma)\ge\rk(\sigma)$.
A cycle has at most its size minus one positions with $\sigma(i)<i$,
so $\rk(\sigma)\ge h$. Thus $C(T)\le h(n-h-1)=Q-m$.

For strictness, every new arrow has length less than $h$: internal gaps
have size at most $h-1$, and the external interval at most $m-1$.
Coordinates $\pm h$ are therefore inherited from the original lift.
By~\eqref{eq:lorenz}, there are at most $n-2h$ coordinates $-h$;
for odd $n$, there is at most one coordinate $+h$.
Equality $C(T)=Q-m$ would force $\rk(\sigma)=h$ and $Z(\sigma)=0$.
There are at least $n-2h$ fixed points of $\sigma$, each corresponding
to a coordinate $-h$. Hence there are exactly $n-2h$ fixed points,
and all other cycles are pairs.

Since $\sigma$ is a shallow involution, its matching chords do not cross
\cite[Corollary~25]{berman-tenner}. A direct four-endpoint proof
is given in Appendix~\ref{app:matching}. The following restrictions use our
original lift. For odd $n$, there is one fixed point and at most one pair
of adjacent circular vertices: each such pair produces a coordinate
$+h$ in $T$. Cutting at the fixed point gives a fully nested matching.
Otherwise two disjoint nonempty parts would each give an adjacent pair;
every noncrossing perfect linear matching has one, by taking a minimal
inner interval. For even $n$, two points are fixed and there is no adjacent
pair: it would require an arrow of length $n-1>2h$ in $g$.
Every pair therefore joins the two arcs between the fixed points;
a pair inside one arc would enclose an adjacent leaf. The arcs have
equal size and the matching reverses their order.

In both cases $\sigma$, and hence $T\bmod n$, is a circular reflection.
Writing it as $i\mapsto c-i\pmod n$ shows that its shortest arrows reverse
two consecutive arcs of sizes $m,n-m$. Every load component has size at
most $\ceil{n/2}$, contrary to the retained original packet of the large
component. This proves strictness.
\end{proof}

\subsubsection{Small invariant blocks}
\begin{lemma}\label{lem:smallblocks}
If the original map preserves consecutive blocks of size at most
$\ceil{n/2}$, it has a word of length at most $N$ for any two cursors.
\end{lemma}
\begin{proof}
First take two invariant blocks of sizes $a,b\ge2$, $a+b=n$.
Put $H=\binom a2+\binom b2=N-ab$ and let $I$ be the target inversion count.
On vertices $u,\ldots,v$, define a comparison sequence recursively by
\[
 W[u,v]=(u,u+1,\ldots,v-1)(v-2,v-3,\ldots,u)W[u+1,v-1],
\]
with $W[u,v]$ empty for $u\ge v$ and empty sweeps omitted.
Each entry is an edge at which to compare.
The first sweep places the maximum at $v$, the return sweep the minimum
at $u$, and recursion sorts the interior. Thus $W$ sorts every list,
uses $\binom k2$ comparisons on $k$ vertices, and moves one step between
successive comparisons. For example, $W[0,3]=(0,1,2,1,0,1)$.
On a reversed list every comparison exchanges, so $W$ is a reduced word
for reversal. Its reverse also sorts every list by Lemma~\ref{lem:bruhat},
since reversal is the maximum in the finite Bruhat order
\cite[Proposition~2.3.1]{coxeter}.
Sort the first block from its middle to the boundary and the second
from that boundary to its middle. The extreme internal edges of the
blocks are two steps apart, so internal movements total
$[\binom a2-1]+2+[\binom b2-1]=H$.

The two boundaries and two orders give endpoint pairs
$(A_1,B_0),(B_0,A_1),(A_0,B_1),(B_1,A_0)$, where
\[
 A_0=\floor{(a-2)/2},\ A_1=\floor{(a-1)/2},\quad
 B_0=a+\floor{(b-2)/2},\ B_1=a+\floor{(b-1)/2}.
\]
For even $n$, $B_i=A_i+m$, so the mean approach cost over the four pairs
is $m$. For odd $n$, one block has a single centre $A$ and the other has
centres $A+m,A+m+1$. Then
\[
 \min_{v\in\{A+m,A+m+1\}}\dist(x,v)=m-\dist(x,A).
\]
Choosing the order gives cost
$m-|\dist(s,A)-\dist(t,A)|\le m$.
Exactly $I$ exchanges are made, so the word length is at most $I+H+m$.

Now let $L$ be the largest original block size. For $L=1$ the map is the
identity. For $2\le L\le m$ take $a=L$, $b=n-L$. Then
\[
 I\le\sum_j\binom{l_j}2\le n(L-1)/2\le L(n-L)-m,
\]
since the difference between the last upper bound and its predecessor
is $L(n/2-L)+(n/2-m)\ge0$.
For $n=2m+1,L=m+1$, we have $I\le m^2$ and $H+m=m^2+m$.
In either case $I+H+m\le N$.
\end{proof}

\subsubsection{Shallow cycles and adjacent ranks}\label{subsec:shallow}
A finite permutation is \emph{shallow} if $Z=\Delta-I-\rk=0$
\cite[Definition~2]{berman-tenner}.
We use the following literature result: write a shallow cycle starting
with its maximum; the remaining word is a separable permutation
\cite[Corollary~31]{berman-tenner}. Separable permutations are built by
direct and skew sums of singletons: for sizes $u,v$, these are
$(\alpha,\beta+u)$ and $(\alpha+v,\beta)$. Reflecting the order gives
the corresponding characterization for a cycle starting with its minimum.

The sum tree has a node with two singleton children, giving adjacent
letters of consecutive ranks. Thus a shallow cycle has an arrow between
consecutive vertices of its ordered support. Inserting a fixed position
at a cut of half-load $w$ increases both $\Delta$ and $I$ by $2w$ and
preserves reflection length; rank compression of the support preserves $Z$.

\begin{lemma}\label{lem:unit}
A nonempty finite permutation without fixed points or unit arrows has $Z\ge2$.
\end{lemma}
\begin{proof}
Suppose $Z=0$ and choose a nonempty load component. Additivity over
components and invariant packet gaps gives zero defect to its packet
and every filling. Lemma~\ref{lem:packetdefect} then makes the packet
a single shallow cycle. If a gap contains active vertices, descend to
a nonempty load component of that filling. Its interval is strictly
smaller, so this descent terminates at a shallow cycle with no active
filling. There are no fixed points, hence its support fills its interval.
The preceding shallow-cycle characterization supplies adjacent ranks,
which are now adjacent physical positions: a unit arrow, a contradiction.
Nonnegativity and evenness of $Z$ give $Z\ge2$.
\end{proof}

For a finite component with a packet of $k$ cycles define
\begin{equation}\label{eq:componentcredit}
 c=Z_{\rm component}-k+\eta_{\rm in},\qquad
 \eta_{\rm in}=\sum_{C\text{ in fillings}}(U_C-1).
\end{equation}
Always $c\ge-1$; $c<0$ is possible only if $k=1$ and $Z=\eta_{\rm in}=0$.
\begin{lemma}\label{lem:rigidity}
If a component has no fixed points or unit arrows, then $c\ge0$.
Equality requires a packet with $k=Z_{\mathcal P}=2$ and no nonempty
internal gaps. If arrows of length two are also absent and some internal
gap is nonempty, then $c\ge2$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:packetdefect} gives $Z_{\mathcal P}\ge2(k-1)$.
If $Z_{\mathcal P}=0$, then $k=1$: with no gaps Lemma~\ref{lem:unit}
would give a unit arrow, while a nonempty gap has $Z\ge2$, hence $c\ge1$.
If $Z_{\mathcal P}>0,k=1$, then $Z_{\mathcal P}-k\ge1$.
If $k\ge3$, then $Z_{\mathcal P}-k\ge k-2\ge1$.
Only $k=2,Z_{\mathcal P}=2$ remains, and every nonempty gap adds at
least two to $c$. This proves the first part.

We need one further observation. If every arrow of a finite permutation
has length at least three and each cycle has half-peak one, then $Z\ge4$.
Take a last packet in the nested decomposition, with empty internal gaps.
Its support fills an interval since there are no fixed positions.
The arrows of the first three positions are positive and cross the cut
after the third position. Its half-load is at least three, so the packet
contains at least three cycles. Its defect is at least $2(3-1)=4$.

If $Z_{\mathcal P}>0$ and a gap is nonempty, $c\ge2$ follows from
$Z_{\mathcal P}-k\ge0$ and $Z_{\rm gap}\ge2$.
If $Z_{\mathcal P}=0$ and $c\le1$, then $k=1$,
$\sum Z_{\rm gap}=2$, and $\eta_{\rm in}=0$.
All filling cycles would have half-peak one, contradicting the preceding
observation on a nonempty gap.
\end{proof}

A cycle of half-peak one is bitonic: its positive arrows form a chain
from minimum to maximum, and its negative arrows a chain back.
Otherwise some cut would have half-load at least two. Such a cycle is
shallow, also seen by successively contracting unit rank arrows in the
two chains. A packet with at least two cycles has half-peak at least two:
at combined peak one, cycle intervals have disjoint interiors and cannot
form a strongly connected component.

\subsubsection{Combined filling capacity}
For a filling of size $b$ put $\kappa=\binom b2-I+S$, where
$S=\sum_C U_C$, and $z=b-2S\ge0$.
Its half-load profile is bounded by $\min(j,b-j,S)$, hence
$\Delta\le2S(b-S)$. By~\eqref{eq:depth},
\begin{equation}\label{eq:kappa}
 \kappa\ge\rk+Z+\frac{z(z-1)}2,\qquad b\le2\kappa+f-2Z.
\end{equation}
Since $\rk\ge S$, we get
$\kappa\ge S+\floor{z/2}=\floor{b/2}$.
Thus $b\le2\kappa+1$ and $\Delta\le2\kappa(\kappa+1)$.
For a family of gaps with $\sum\kappa_i\le T$ and total size $x$,
\begin{align}\label{eq:kappasum}
 x&\le2T+\sum f_i-2\sum Z_i,\nonumber\\
 \sum\Delta_i&\le2T(T+1),\nonumber\\
 \sum\Delta_i&\le2(T-\sum Z_i)^2\le2T^2\quad\text{if }\sum f_i=0.
\end{align}
For the first displacement bound sum the individual bounds and use
$\sum\kappa_i^2\le T^2$. For the second, use
$b_i\le2(\kappa_i-Z_i)$ and $\Delta_i\le b_i^2/2$.

\subsection{A large shallow shell}\label{sec:shell}
Assume $n\ge11$, the load is finite, and a large component has an outer
packet of defect zero. This packet is a single shallow cycle $A$.
Let its extreme positions be $0,W$, with $W>h$, and its support size
$r=2l+\eta\ge4$. Write $b_i$ for internal gap sizes and
$e=n-1-W\ge2$ for the external interval containing another component.
Put $s=n-r=\sum b_i+e$. These intervals are invariant and their fillings
are arbitrary. Define
\begin{gather*}
 H=l(n-l)-\Delta_A\ge0,\qquad \max\lambda_A=2U,\\
 g=(b_1,\ldots,b_{r-1},e),\qquad o=\#\{i:g_i\text{ odd}\},\\
 T=2\floor{(s+\eta)^2/4}-\sum_i g_i^2.
\end{gather*}
The same averaging of zero-winding cycles as in Section~\ref{sec:connected}
proves $H\ge0$.

\subsubsection{A route through reversed gaps}
Reverse each interval $g_i$ and retain $A$, obtaining $\overline F\succeq F$.
Exchange adjacent target values $W,W+1$. The outer reversal pair
$(W+1,n-1)$ merges with $A$, giving a root spanning the entire finite
window. Its peak remains $2U$; the other cycles are nested pairs.
The resulting map $G$ satisfies
\[
 \Delta_G=\Delta_{\overline F}+2,\quad I_G=I_{\overline F}+1,
 \quad I_{\overline F}+\Delta_{\overline F}
 =2\Delta_A-r+1+\sum_i\bigl(g_i^2-\ceil{g_i/2}\bigr).
\]
Here $I_A=\Delta_A-r+1$, and a reversed interval of $b$ positions has
$I+\Delta=b^2-\ceil{b/2}$.
There remain $j=(s-o)/2-1$ pairs. The two-arc excess for $G$ is
$m-U-j-1=\floor{(r+o)/2}-U\ge0$.
Internal excesses are no greater: for a reversal,~\eqref{eq:quadratic}
gives $K^2\le b\bmod2$, and the root load is at least two.
The new bridge is empty; the external gap of a root spanning all $n$
positions has excess zero. Service and Lemma~\ref{lem:bruhat} now give
an original word with
\begin{equation}\label{eq:shellE}
 |w|-N\le E:=3-U-2H-p-T.
\end{equation}

\subsubsection{Two rank adjacencies and controlled contractions}
A shallow cycle without an arrow joining its minimum and maximum has
arrows across two distinct adjacent-rank gaps. To see this, write the
cycle starting at its minimum; its suffix is separable. Reverse the
cycle direction if needed to make its top decomposition a direct sum
$\alpha\oplus\beta$. The last, upper part $\beta$ has length at least two:
otherwise the maximum would be last, giving the prohibited extreme
arrow. There is a rank adjacency inside $\beta$. If $|\alpha|\ge2$
there is another inside $\alpha$; if $|\alpha|=1$, the arrow from rank
$0$ to rank $1$ supplies the second.

Here the extreme arrow is prohibited by $W>h$. Also $r>2U$:
if $r=2U$, every arrow would cross a maximum-load cut, whereas at most
one adjacent-rank gap straddles that cut.

In the following contractions, first replace the ordered support by ranks
$0,\ldots,r-1$. Record the original physical arrow before each contraction;
its physical length is retained when estimating $S_{\rm sel}$.
Contracting a unit rank arrow of a shallow cycle preserves its defect.
For an arrow $i\to i+1$, remove the corresponding permutation point
and standardize rows and values. If the cut has half-load $w$, then
$\Delta$ drops by $2w$, $I$ by $2w-1$, and rank by one.
Reflection handles negative arrows. After successive contractions,
each vertex represents an interval of original ranks; the selected
arrows form a path within it. Arrows between blocks are original arrows
with their original signs.

Choose positive thresholds $a,z$ for the two signs and stop when either
threshold is reached. At most $k\le a+z-1$ arrows have been selected.
If the sign with threshold $a$ is reached, let $S_{\rm sel}$ count only
the total original physical length of selected arrows of that sign.
The sum of their original rank lengths
is at most $az$.
Indeed a block of $A_i$ ranks, with $a_i$ selected arrows of that sign
and $k_i=A_i-1$ selected arrows in all, contributes at most
$a_i(A_i-a_i)$, since sources and targets are distinct. Thus
\[
 \sum_i a_i(A_i-a_i)=a+\sum_i a_i(k_i-a_i)
 \le a+a(k-a)\le az.
\]
At most $\min(a,z)$ of the selected arrows cross a given hole:
in a block, arrows of that sign form $A_i-a_i$ monotone paths, and
$A_i-a_i\le k-a+1\le z$. If the available holes have total length $c$,
we obtain the physical length bound
\begin{equation}\label{eq:selected}
 S_{\rm sel}\le az+\min(a,z)c.
\end{equation}

\subsubsection{A dominant internal gap}
Figure~\ref{fig:contraction-blocks} distinguishes the ranks being contracted
from the physical gaps whose lengths remain in~\eqref{eq:selected}.
\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{contraction_blocks_en.pdf}
\caption{A local rank contraction merges two consecutive support vertices
into an interval block. A gap avoided by all selected arrows remains between blocks.}
\label{fig:contraction-blocks}
\end{figure}
Suppose $b>s/2$, put $c=s-b-e$, and $v=2b-s>0$.
Contract only adjacencies avoiding the distinguished gap. After
$k\le v-2$ contractions an extreme arrow in the rank cycle would have
original physical length at least
$r-1-k+b\ge n-b+1>h$, which is impossible.
There are therefore two distinct rank adjacencies, at least one avoiding
the gap. Since $b+1\le h$, we have $v\le r-3$; before each required
selection ($k\le v-2$), the current cycle has at least five vertices.

Whenever the stopping thresholds leave $l-j$ original arrows of the
attained sign, their original displacement sum and~\eqref{eq:lorenz} give
\[
 \Delta_A-2S_{\rm sel}\le(l-j)(n-l+j),\qquad
 H\ge j(s+\eta+j)-2S_{\rm sel}.
\]
This uses the remaining original arrows, rather than a new majorization
claim for the contracted cycle.
After reflection if needed, the original sign counts are
$l+\eta+d,l-d$, with $d\ge0$. Put $j=\floor{(v-\eta)/2}$.
If $j\le d$, the original sign capacity gives
$H\ge d(s+\eta)+d^2\ge j(v+2e-\eta-j)$.
If $j>d$, use thresholds $j+\eta+d$ and $j-d$.
Their sum is $2j+\eta\le v$, so the required contractions are allowed.
The sign reaching its threshold has $l-j$ original arrows left.
Apply~\eqref{eq:lorenz} to these arrows and then~\eqref{eq:selected}:
\begin{align*}
 H&\ge j(s+\eta+j)-2S_{\rm sel}\\
  &\ge j(v+2e-\eta-j)+2d(d+\eta)+2dc.
\end{align*}
In either case,
\begin{equation}\label{eq:shellinternalH}
 H\ge j(v+2e-\eta-j),\qquad
 4H\ge(v-\eta)^2-((v-\eta)\bmod2)+8je.
\end{equation}

If every $g_i\le s/2$, then $T\ge0$.
For $U=1$ the cycle is bitonic, $\Delta_A=2W$, and
\[
 H=(l-2)^2-2+(l-2)(\eta+\sum b_i)+le\ge2(e-1)\ge2.
\]
For $U\ge3$,~\eqref{eq:shellE} is also paid.
Only $U=2,H=p=T=0$ remains. If $\eta=1$, then $T\ge s\ge2$,
a contradiction. If $\eta=0$, equality $T=0$ forces exactly two
nonempty intervals of equal size: the external $e$ and one internal gap.
Equality $H=0$ forces equal sign counts; removing any one arrow
from~\eqref{eq:lorenz} gives $|d_i|\ge e+1$ for every root arrow.
But one of the two rank adjacencies crosses an empty gap and is a unit
arrow, a contradiction.

For an internal $b>s/2$,~\eqref{eq:shellE} gives
\begin{equation}\label{eq:shellinternalE}
 2E\le6-2U-p-4H+v^2-\eta(2s+1).
\end{equation}
Substituting~\eqref{eq:shellinternalH}, for $\eta=1$ we get
$2E\le4-2U-4(c+e)-8je<0$; for $\eta=0,j\ge1$ we get
$2E\le6-2U-8je<0$.
If $\eta=0,j=0$, then $v=p=1$ and $2E\le6-2U-4H$.
The cases $U\ge3$ and $U=1$ are already paid.
For $U=2,H=0$, the original prefix bound requires
$|d_i|\ge\ceil{(s+1)/2}>c+1$.
Yet a rank adjacency avoiding the dominant gap has length at most $c+1$,
again a contradiction.

\subsubsection{A dominant external interval}
Suppose $e>c:=\sum b_i$, and put $t=e-c\ge1$.
Since $W>h$, $t\le r-2-p$. Now contract any unit rank arrow.
If the threshold sum is at most $t$, stopping takes at most
$t-1\le r-3$ contractions, so unit rank arrows do not run out.
Use sign counts $l+\eta+d,l-d$, $d\ge0$, as above.
With $j=\floor{(t-\eta)/2}$, the preceding sign argument, applied to
all holes of total length $c$, gives the following. When $j>d$,
$S_{\rm sel}\le(j+\eta+d)(j-d)+(j-d)c$, so
\[
 H\ge j(t-\eta-j)+2d(d+\eta)+2dc
 \ge\floor{(t-\eta)^2/4}.
\]
When $j\le d$, the sign-capacity bound $H\ge d(s+\eta)+d^2$
is at least the same quantity. Hence
\begin{equation}\label{eq:externalH}
 H\ge\floor{(t-\eta)^2/4}.
\end{equation}
We have $2E\le6-2U-p-4H+t^2-\eta(2s+1)$.
For $\eta=1$ this gives $2E\le4-2U-4c$; for $\eta=0$ it gives
$2E\le6-2U$. Only $U=1$, or $\eta=0,U=2$, remains.

For $U=1$, $\Delta_A=2(r+c-1)$.
If $r=2l$, $l\ge2$, then
\[
 E\le-2l^2+8l-2-4(l-1)c-2lt+t^2/2-p/2.
\]
The function $t^2/2-2lt$ decreases on $1\le t\le2l-2$.
For $l\ge3$ even its value at $t=1,c=0$ is negative.
For $l=2$ only $t=1,2$ occur. At $t=1$, $e\ge2$ implies $c\ge1$;
at $t=2$, substitution gives $E\le0$.
If $r=2l+1$, $l\ge2$, then
\[
 E\le3/2-2l^2+6l-(4l-2)c-(2l+1)t+t^2/2-p/2.
\]
Here $t\le2l-1$. For $l\ge3$ it suffices to take $t=1,c=0$.
For $l=2,t=1$ we have $c\ge1$; for $t\ge2$, use $t=2,c=0$.
All these values are nonpositive.

Finally suppose $r=2l,U=2$. Put $K_*=H-\floor{t^2/4}\ge0$.
Exactly,
\[
 E=1-2K_*-(c^2-\sum b_i^2).
\]
If $E>0$, then $K_*=0$ and at most one internal gap is nonempty.
The root displacement is at most $4(r+c-2)$, hence
\[
 K_*\ge l^2-8l+8+lt-\floor{t^2/4}+(2l-4)c.
\]
The expression $lt-\floor{t^2/4}$ strictly increases on
$1\le t\le2l-2$. For $l\ge6$, the lower bound is at least
$l^2-7l+8\ge2$.
For $l=5,t=1$, we need $c\ge1$, giving $K_*\ge4$;
for $t\ge2$, $K_*\ge2$. The value $l=2$ is excluded by $r>2U$.
For $l=3$, only $(t,c)=(1,1),(1,2),(2,0),(2,1),(3,0)$ remain;
for $l=4$, only $(1,1),(2,0)$ remain.
At $t=1$ we have $H=0$: the original prefix bound requires
$|d_i|\ge c+1>1$, but the single nonempty gap and the two rank
adjacencies force a unit arrow. All other cases have $n=8,9,10$,
contrary to $n\ge11$.
\begin{proposition}\label{prop:shell}
For $n\ge11$, a large finite component with a shallow outer packet and
arbitrary fillings is paid within length $N$ for every pair of cursors.
\end{proposition}

\subsection{Exactly two finite components}\label{sec:two}
Let $n\ge11$. If both components are small, apply
Lemma~\ref{lem:smallblocks}; otherwise there is a unique large component.
Proposition~\ref{prop:shell} handles a large packet of defect zero.
It remains to consider positive defect of the large packet.
Let $g\le g_*$ be the separator widths, $a=g+g_*-2\le f$, and
$v\ge2$ the size of the smaller component. For every internal gap of
either original packet put $\gamma_i=\binom{b_i}2-I_i$.
Retain the large packet, reverse its gaps, and reverse the entire
external interval of length $v+a$.
Lemma~\ref{lem:invcap} and additivity give
\begin{equation}\label{eq:twocap}
 \delta\ge\sum_i\gamma_i+av+a(a-1)/2+1.
\end{equation}
To include gaps of the smaller component, use
$I_{\rm other}+\sum_{i\text{ other}}\gamma_i\le\binom v2$.
The positive-defect large packet has at least four vertices;
Lemma~\ref{lem:packetdefect}, including the other component's contribution,
gives $\delta\ge2$.

For the component contributions~\eqref{eq:componentcredit},
\begin{equation}\label{eq:twocredit}
 U+c_{\rm big}\ge2,\qquad c_{\rm other}\ge-1.
\end{equation}
For $k\ge2$ use $Z_{\mathcal P}-k\ge k-2\ge0$ and $U\ge2$.
For $k=1$, positive defect is at least two, and the peak is not one,
since a cycle of half-peak one is shallow.

\subsubsection{All gaps}
Lemma~\ref{lem:reserves} gives $\eps\ge f-1$.
If $\delta\ge3$, then $\gamma_i\le\delta-1$ and
Lemma~\ref{lem:triangle} imply $K_i\le\delta-1$:
$K_i\ge\delta$ would give $\delta(\delta-1)\le2(\delta-1)$.
Therefore
\[
 2g+K_i-w_i\le\delta+2g-3\le\delta+\eps,
\]
since $2g-2\le a\le f$.
If $\delta=2$,~\eqref{eq:twocap} forces $a=0$, so $g=g_*=1$,
$\gamma_i\le1$, and $K_i\le2$; the old-gap excess is at most $2\le D$.

The unpaid external excess satisfies
$E_{\rm ext}\le a+g+1-\delta-\eps$.
Using $2g\le a+2$, $v\ge2$, and~\eqref{eq:twocap}, we obtain
\[
 2E_{\rm ext}\le2-a^2-2\eps.
\]
If $(a,\eps)\ne(0,0)$, integrality gives $E_{\rm ext}\le0$.
If $a=\eps=0$, then $g=1$ and $E_{\rm ext}\le2-\delta\le0$.
A new bridge costs no more than the external arc.

\subsubsection{The two-arc peak and the single activity exception}
Rewrite~\eqref{eq:Pdef} using component contributions:
\begin{equation}\label{eq:twopeak}
 P=2g-U-c_{\rm big}-c_{\rm other}-A-1\le2g-A-2.
\end{equation}
The activity bounds give $A\ge2g-2$, except for
\begin{equation}\label{eq:twoexception}
 f=a=2,\quad p=0,\quad\eps=1,\quad g=g_*=2,\quad A=0.
\end{equation}
Here is the exhaustive check. For $f\ge4$, $\eps\ge f$ and $A\ge f$;
for $f\le1$, $g=1$; for $f=3$, $A\ge2$ and $g\le2$.
For $f=2,p=1$, the parity of $\eps$ and the activity bounds give
$\eps\ge2$. For $f=2,p=0$, only~\eqref{eq:twoexception} remains.

In this exceptional tuple there are no fixed positions inside components,
and both sign counts are $m-1$: a smaller count at most $m-2$ would give
$\Delta\le m^2-4$, whereas $\Delta=m^2-1$.
A unit arrow, together with the prefix of the other arrows of that sign,
would require $\eps\ge2^2-2=2$. Thus unit arrows are absent.
By Lemma~\ref{lem:rigidity}, both component contributions are nonnegative.
If $P>0$,~\eqref{eq:twopeak} forces
$U=2,c_{\rm big}=c_{\rm other}=0$. The same lemma excludes internal gaps
in both components. Their sizes $L_1,L_2$ satisfy $L_1+L_2=2m-2$, and
\[
 \Delta\le4(L_1-2)+4(L_2-2)=8m-24<m^2-1,
\]
since the difference is $(m-4)^2+7$. This is a contradiction.
Every two-component target is therefore paid for $n\ge11$.

\subsection{At least three components: a finite cutoff}\label{sec:many}
After Lemma~\ref{lem:smallblocks} and Proposition~\ref{prop:shell}, there
remains a unique large component of size $L>\ceil{n/2}$ whose packet
has positive defect. Let the other $t=\rho-1\ge2$ components have sizes
$l_j\ge2$, put $v=\sum_j l_j$, and let $a$ count fixed positions outside
all components. Then
\begin{equation}\label{eq:manygeom}
 L=2m+p-a-v,\quad v+a\le m-1,\quad
 B\le a+t-\ind{a>0}.
\end{equation}
The last bound follows from $\sum g_j=a+t+1$ and
$g_*\ge1+\ind{a>0}$.

\subsubsection{Inversion reserve between outside components}
Retain the large packet, reverse its internal gaps, and reverse the entire
external interval of size $v+a$. The strict part of
Lemma~\ref{lem:invcap} gives
\begin{align}\label{eq:crossreserve}
 \delta&\ge\sum_{\rm all}\gamma_i+M_{\rm actual}+1,
 &M_{\rm actual}&=\binom{v+a}2-\sum_j\binom{l_j}2\ge M,\nonumber\\
 M&=2(t-1)(v-t)+av+a(a-1)/2.
\end{align}
The sum includes internal gaps of all packets. Reversing gaps inside an
outside interval cannot exceed its full capacity $\binom{l_j}2$.
For the last inequality write $l_j=2+x_j$, $x_j\ge0$; the discarded
remainder is $\sum_{i<j}x_ix_j$. Also
\[
 M-2(a+t)=2(t-1)(v-2t)+2t(t-2)+a(v-2)+a(a-1)/2\ge0.
\]
By Lemma~\ref{lem:triangle}, old gaps have excess
$2B+K_i-w_i\le2B+\gamma_i-1\le\delta-1\le D$.
The external excess is
$2B+g_*-1=B+a+t\le2(a+t)\le\delta$.
New bridges cost no more. Thus only~\eqref{eq:Pdef} remains, with necessary bounds
\begin{equation}\label{eq:Pbounds}
 P\le2B+t-U-A,\qquad P\le2B+m-U-2-M-\eps.
\end{equation}

\subsubsection{Density, area, and short outside arrows}
Let $R_0$ be the number of active vertices of the large packet.
We have $R_0\ge4$: a two- or three-cycle would have an extreme arrow
of length $L-1>h$, while two nontrivial cycles require at least four vertices.
Take all nonempty internal gaps of the large packet and all $t$ outside
components. Denote their lengths by $s_i$, including singleton gaps, and put
\[
 r=R_0+a,\quad V=\sum_i s_i=n-r,\quad
 S_2=\sum_i s_i^2,\quad H_0=V^2-2S_2.
\]
Each length is at most $m-1$, $V\le2(m-1)$, and at least $t$ lengths
are at least two. The bound on $V$ follows from $R_0\ge4$.

For a finite interval of size $s_i$ with $f_i$ fixed points,
$2\Delta_i\le s_i^2-f_i^2$: the smaller sign count is at most
$(s_i-f_i)/2$. Remove the arrows of all these intervals from the original
sign prefixes. If $y_+,y_-$ are $m$ minus the remaining sign counts, then
\[
 \eps+\Delta_{\rm intervals}\ge y_\pm(y_\pm+p),\qquad
 y_++y_-=V+a-p.
\]
Adding and completing the square gives
$4\eps+p\ge(V+a)^2-4\Delta_{\rm intervals}$, whence
\begin{equation}\label{eq:density}
 2A\ge H_0+2(V-1)a+a^2+2\sum_i f_i(f_i-1)+p
 \ge H_0+2(V-1)a+a^2+p.
\end{equation}
The discarded sum is nonnegative since every $f_i$ is an integer.

The large packet's half-profile is bounded by $\min(j,L-j,U)$.
Even if the maximum $U$ occurs in another component, $2U\le L$,
since that component is smaller. Thus
\begin{equation}\label{eq:area}
 \Delta_{\rm core}\le2U(L-U),\qquad
 2(Q-\eps)\le4U(L-U)+S_2.
\end{equation}
Each outside component has an arrow of each sign of length at most
$l_j-1$. Removing one of each, with
$x=m-\min(k_+,k_-)\ge0$, gives
\[
 \eps\ge(x+t)(x+t+p)-2(v-t),\qquad f\le2x+p.
\]
Since $t\ge2$, the expression
$x^2+px+(2t-4)x+p(t-2)$ is nonnegative. Therefore
\begin{equation}\label{eq:shortexternal}
 \eps\ge2f+t^2-2(v-t).
\end{equation}

\subsubsection{Absolute bounds for an unpaid case}
Suppose $P\ge1$. From~\eqref{eq:Pbounds}, the activity bounds,
and~\eqref{eq:shortexternal}, we obtain
\begin{align}\label{eq:absolutebounds}
 2\eps+p&\le3f+3t-2,&(f-3)^2&\le6t+5-p,\nonumber\\
 f&\le t+5,&\eps&\le3t+6,& U&\le3t+1,\nonumber\\
 4v&\ge2t^2+t+2.
\end{align}
The first row follows from $A\le2a+3t-2\le2f+3t-2$ and
$f^2\le4\eps+p$. If $f\ge t+6$, the square bound contradicts
$(t+3)^2>6t+5$. The bound on $\eps$ follows.
If $a=0$, $U\le3t-1$. If $a>0$, then
$U\le3f+3t-3-2\eps-p$, so
$2U\le6t+3-(f-3)^2-p\le6t+3$.
The last row compares the upper and lower bounds on $2\eps$.

For $t\ge3$, integrality gives $2v\ge t^2+3$.
The second bound in~\eqref{eq:Pbounds} and~\eqref{eq:manygeom} give
$m\ge2(t-1)v-2t^2+4$. Hence
\begin{equation}\label{eq:cubic}
 m\ge t^3-3t^2+3t+1\quad(t\ge3).
\end{equation}
Since $V\ge2t\ge4$,~\eqref{eq:density} and $A\le2a+3t-2$
give $H_0\le6t-3$.

Either $m\le42t+23$, or $m\ge42t+24\ge12U+2\eps$.
In the latter case, $S_2\le(m-1)V$ and~\eqref{eq:area} imply
\begin{equation}\label{eq:rbound}
 r\le8U-2-p\le24t+6-p.
\end{equation}
Here is the algebra. Weaken $L\le n$ in the area bound to get
\[
 (m-1)(r-(8U-2-p))+4U^2-8U-4Up+2+2p-2\eps\le0.
\]
If $r\ge8U-1-p$, the left side is at least
$m+4U^2-8U-4Up+1+2p-2\eps>0$, since $m\ge12U+2\eps$.
This proves~\eqref{eq:rbound}.

\begin{lemma}[Square envelope]\label{lem:squareenvelope}
Suppose the lengths sum to $V\le2M_0$, their maximum is $x\le M_0$,
and $S_2\le x^2+(V-x-w)^2+w^2$ for $w\ge0$. Then
\begin{equation}\label{eq:squareenvelope}
 S_2\le M_0^2+(V-M_0-w)^2+w^2,\qquad
 H_0\ge4M_0w-(2M_0-V+2w)^2.
\end{equation}
\end{lemma}
\begin{proof}
If $x\ge V-M_0-w$, use convexity of
$z^2+(V-z-w)^2+w^2$ on $[V-M_0-w,M_0]$.
Its endpoint values coincide, so its value at $x$ is at most that value.
If $x<V-M_0-w$, use $S_2\le xV\le(V-M_0-w)V$.
The proposed upper bound minus the latter expression is
$(M_0+w)(2M_0-V)+2w^2\ge0$.
Expanding squares gives the second bound.
\end{proof}

Take $M_0=m-1$. If at least three intervals are nonempty, use $w=1$:
after removing the largest, at least two positive integer parts remain.
If at least $t-1$ lengths of size at least two remain, use $w=2(t-2)$.
Concentrate the remaining mass in one part, leaving $t-2$ parts of size
two; this gives the stronger bound
$(V-x-w)^2+4(t-2)\le(V-x-w)^2+w^2$.

For $t=2$, the large branch begins at $m\ge108$.
Equation~\eqref{eq:rbound} gives $R_0\le54-p<L$, so there is a nonempty
internal gap as well as two outside intervals. With $w=1$ we get
$H_0\ge4(m-1)-(r-p)^2$. Since $H_0\le9$, this implies $m\le732$.

For $t\ge3$, removing the largest interval leaves at least $t-1$ outside
lengths. With $w=2(t-2)$ and~\eqref{eq:rbound},
\begin{equation}\label{eq:largecutoff}
 8(t-2)(m-1)\le(28t-4)^2+6t-3.
\end{equation}
Together with~\eqref{eq:cubic}, this would require
$8t^4-40t^3-712t^2+170t-13\le0$.
At $t=13+z$, $z\ge0$, its left side is
$8z^4+376z^3+5840z^2+31682z+22477>0$.
In the small branch $m\le42t+23$, the contradiction is
$t^3-3t^2-39t-22>0$ for $t\ge13$; after $t=13+z$, all coefficients
are positive. For $t=3,\ldots,12$, the maxima of the small bound
and~\eqref{eq:largecutoff} are, respectively,
$802,731,772,842,923,1010,1100,1192,1285,1379$.
Thus
\begin{equation}\label{eq:finitebox}
 P\ge1\quad\Longrightarrow\quad 2\le t\le12,\quad m\le1379,
 \quad n\le2759.
\end{equation}
This analytic cutoff is proved before any computation is used.

\section{The complete finite certificate}\label{sec:certificate}
Appendix~\ref{app:code} contains the full program. We now justify its
ranges and each kind of rejection. The code first enumerates necessary
integer parameters, then the small actual outside components.

\subsection{Scalar parameters and necessary filters}
The code accepts a threshold $k=1$ or $k=2$; the proof uses $k=1$.
If $P\ge k$, replace the actual $B$ by its upper bound: every estimate
used below is thereby weakened. Put
\begin{align*}
 B&=a+t-\ind{a>0},&
 M&=2(t-1)(v-t)+av+a(a-1)/2,\\
 L&=2m+p-a-v,&x&=L-R_0,&h_0&=m+p-2,\\
 T&=2B+m-U-2-M-\eps-k,&
 E_2&=(v-2t+2)^2+4(t-1).
\end{align*}
Equation~\eqref{eq:crossreserve} and the definition of $P$ give
$\sum_{\rm all}\kappa_i\le T$, in particular $T\ge0$.
Here $\kappa_i=\gamma_i+S_i$ ranges over internal gaps of all packets.
Besides~\eqref{eq:absolutebounds}--\eqref{eq:finitebox}, we need even
$Q-\eps$, $x\le2T+f-a$, and
\begin{align}\label{eq:filters}
 \sum_{\rm big}b_i^2&\le\min\{J(x),4T^2+2T+x\},\nonumber\\
 2\Delta_{\rm external}&\le E_2-(v\bmod2),\nonumber\\
 2\Delta_{\rm big\ fill}&\le4T\bigl(T+\ind{f>a}\bigr),\nonumber\\
 (x+v+a)^2&\le4\eps+p+4(\Delta_{\rm external}+\Delta_{\rm big\ fill}),
\end{align}
where $J(x)=x^2$ for $0\le x\le h_0$, and
$J(x)=h_0^2+(x-h_0)^2$ for $h_0\le x<2h_0$.
Indeed $x\le L-4<2h_0$. Concentrating lengths subject to $b_i\le h_0$
gives $J$. Since $\floor{b_i/2}\le\kappa_i$, we have
$b_i^2\le4\kappa_i^2+2\kappa_i+b_i$; summation gives the other square
bound. Outside lengths are at least two, hence $\sum l_j^2\le E_2$ and
$2\Delta_{\rm external}\le E_2-(v\bmod2)$.
The remaining estimates are~\eqref{eq:kappasum} and the original sign
prefixes used to derive~\eqref{eq:density}.

The program loops over the following ranges:
\[
 \begin{gathered}
 2\le t\le12,\quad p\in\{0,1\},\quad0\le f\le t+5,
 \quad0\le\eps\le3t+6,\\
 0\le a\le f,\quad1\le U\le3t+1,\quad
 2t+a+1\le m\le1379,\quad2t\le v\le m-a-1,
 \quad0\le x\le L-4.
 \end{gathered}
\]
For $t\ge3$,~\eqref{eq:cubic} strengthens the lower bound on $m$.
Equation~\eqref{eq:shortexternal} strengthens the lower bound on $v$,
and $T\ge0$ its upper bound.

Exact square-root bounds accelerate the loop over $x$ while preserving
all admissible rows. If
\begin{gather*}
 B_0=4T^2+2T,\qquad E_0=E_2-(v\bmod2),\\
 E_1=4T(T+\ind{f>a}),\qquad W=2(Q-\eps)-4U(L-U),
\end{gather*}
then necessarily
\begin{align*}
 J(x)+E_2&\ge W,&x+B_0+E_2&\ge W,\\
 (x+v+a-1)^2+2v-1+p-2(B_0+E_2)&\le2A,\\
 (x+v+a)^2&\le4\eps+p+2E_1+2E_0.
\end{align*}
These follow directly from~\eqref{eq:area},~\eqref{eq:density},
and~\eqref{eq:filters}, and give the integer square roots in the code.
The square argument is nonnegative on each branch of $J$; every remaining
$x$ is tested against the full density bound~\eqref{eq:density}.
Duplicate rows from the two branches are removed by a set.

\subsection{All outside permutations and the sign tests}
For each scalar row the program checks $v-2(t-1)\le5$.
This is an outcome of the complete scalar enumeration, not an imposed
restriction. Thus every outside component has size two through five.
The function \texttt{make\_catalogue} enumerates all permutations of those
sizes and retains exactly those with connected load.
The function \texttt{describe} computes cycles, passages, the root packet,
and its load independently from the permutation.

For an outside family compute $I_e,\Delta_e,S_e,c_e,f_e$.
Here $S_e$ includes only fillings of outside packets, and $c_e$ sums
the component contributions~\eqref{eq:componentcredit}.
Put $f_b=f-a-f_e$, the number of fixed points in the large component.
The exact form of~\eqref{eq:Pdef} and strict inversion capacity require
\begin{align}\label{eq:exactrefine}
 c_{\rm big}&\le2B-U-c_e-A-1-k,\nonumber\\
 \sum_{\rm big}\kappa_i&\le2B+m-U-2-\eps-k
       -\bigl[\binom{v+a}2-I_e\bigr]-S_e.
\end{align}
Filling length, displacement, and density are tested again using these
exact outside quantities. The restriction $R_0\ge2U$ is used only when
no outside packet attains $U$. Rounding the displacement capacity down
to $2\floor{S_2/4}$ is valid: finite displacement is even and at most $S_2/2$.

For a sign $s$, put $x_s=m-k_s$, where $k_s$ counts its arrows.
Then $x_++x_-=f-p$. If $r$ arrows of that sign have been selected,
with total absolute length $b$, majorization of the remaining arrows gives
\begin{equation}\label{eq:tailsigns}
 \eps\ge(x_s+r)(x_s+r+p)-2b.
\end{equation}
The function \texttt{signs\_ok} tests every prefix of the sorted absolute
outside arrow lengths and every possible $x_s$.
The inequality $x_s(x_s+p)\le\eps$ implies
$-\eps-2\le x_s\le\eps+2$, so the range is exhaustive.
Adding a hypothetical arrow of length one or two tests whether such an
arrow can occur in the large component. If both signs fail, that length
is excluded.

After these necessary tests, the code uses only the two parts of
Lemma~\ref{lem:rigidity} and the explicit route below:
\begin{center}
\begin{tabular}{@{}p{.21\textwidth}p{.74\textwidth}@{}}\toprule
Branch & Mathematical basis\\\midrule
\texttt{creditCuts} & $f_b=0$, no unit arrows: $c\ge0$; $c=0$ requires $x=0$.\\
\texttt{bitonicCuts} & No lengths $0,1,2$, $x>0$: $c\ge2$.\\
\texttt{tourCuts} & The direct three-port route below.\\
\bottomrule\end{tabular}
\end{center}
Thus every rejection has a necessary mathematical justification.
No independent global majorization is assumed for the outside maps.

\subsection{Enumeration output and the remaining routes}
For $k=1$ there are 757 distinct scalar rows and 13\,009 outside families.
The geometric and sign tests retain 691 families. The first part of
Lemma~\ref{lem:rigidity} rejects 682, and its second part rejects seven.
The two remaining rows have
\[
 n\in\{16,20\},\quad p=f=\eps=a=0,\quad U=4,
 \quad x=0,\quad c_{\rm big}=0,
\]
with two adjacent unit pairs outside. By rigidity the large packet has
$k=Z=2$ and no gaps. Altogether $q=4$, $Z=2$, and $A=0$, so $D=m-2$.
Since $a=0$, place the two outside pairs at positions $0,\ldots,3$;
their ports are $0,2$. Serving the large root at a peak port costs
$\Delta_{\rm core}-8$ rotations, while each pair needs zero internal rotations.

For $n=16,20$, \texttt{three\_port\_max} checks every position of the third
port and both cursors. For each of the six orders of the three ports,
it adds shortest circular distances. The maximum over cursor and port
positions of the minimum of these six lengths is $n$.
These are explicit admissible walks; they need not be optimal among all
walks. After redundant $X$ letters are deleted,
\[
 |w|\le C+\Delta-12+n
 =N-(m-2)-12+2m=N+m-10\le N.
\]
The number of untreated rows, \texttt{survivors}, is zero.
Together with the already paid gaps, this completes $\rho\ge3$.

\subsection{Reproducibility and exact arithmetic}
The program uses the C++17 standard library and signed 64-bit integers.
Assertions must remain enabled. In the proved ranges, square-root
radicands are less than $3\cdot10^7$; even the square of an intermediate
binary-search value is less than $9\cdot10^{14}<2^{63}$.
All other products have absolute value below $10^{16}$.
If the numerator of the upper bound on $v$ is negative, there is no
admissible positive $v$, so that pass is empty.

For small sizes, BFS enumerates all $n!$ permutations for $4\le n\le10$
using bijective Lehmer ranks, checking all three outgoing edges.
It asserts that exactly $n!$ states were reached. The diameters are
\begin{center}
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n$ &4&5&6&7&8&9&10\\\midrule
$D_n$ &6&10&15&21&28&36&45\\\bottomrule
\end{tabular}
\end{center}
This checks ordinary permutations; it makes no bound assertion for an
arbitrarily prescribed affine lift at small $n$.

\section{Completion of the proof and reproduction}\label{sec:finish}\label{sec:computer}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
BFS covers $4\le n\le10$. Let $n\ge11$ and choose an arbitrary target
list. Choose the lift and final phase $c$ as in Section~\ref{sec:lift}.
They satisfy the original constraints~\eqref{eq:lorenz}.
If the load is connected, apply Theorem~\ref{thm:connected}.
Otherwise a zero edge gives a common finite window.
Lemma~\ref{lem:smallblocks} covers small components;
Proposition~\ref{prop:shell} covers a large shallow component;
Section~\ref{sec:two} covers two components; and
Sections~\ref{sec:many}--\ref{sec:certificate} cover all remaining cases.
A zero lift needs only a shortest rotation, at most $m\le N$ letters.

Every construction for $n\ge11$ allows arbitrary initial and final
physical cursors. Take them to be $0$ and the chosen $c$.
Token $i$ ends at physical position $p_i+c$, so reading from cursor $c$
gives exactly the target list, without an extra rotation.
Thus $D_n\le N$. Theorem~\ref{thm:lower} gives the
reverse inequality. The sizes $n=1,2,3$ are checked directly.
\end{proof}

To reproduce the finite part, save the complete C++17 program from
Appendix~\ref{app:code} as \texttt{upper\_bound.cpp}, then run:
\begin{Verbatim}[fontsize=\small,breaklines=true]
c++ -O3 -std=c++17 upper_bound.cpp -o /tmp/lrx-certificate
/tmp/lrx-certificate 1
\end{Verbatim}
Assertions must remain enabled: do not use \texttt{-DNDEBUG}.
Compare the output with the complete reference output printed after the
program in Appendix~\ref{app:code}. The final refinement check must report
\texttt{survivors=0}.

\section{Formalization}
We have also formalized the proof of the main result in Lean 4. It is available at the repository~\cite{lrxformalization} and was created with the help of our agentic system discussed in the Introduction.


\section{Acknowledgements}
We thank the members of the CayleyPy collaboration for useful related discussions. F.L.-M. also thanks A. Guerrieri and B. Stefanski for discussions. The work of F.L.-M. was supported by the
STFC grants APP69281 and ST/C004225/1. F.L.-M. is grateful to Anthropic for access to
their models through the Claude Team plan for scientists. 

\appendix
\section{Details of the independent lower-bound proof}\label{app:lower}
This appendix proves all steps used in Section~\ref{sec:lower}.
The triangle-parity observation is shared with the argument in
\cite[Section~4.2]{cayleypy}; the two-colour rule is a standard balance
criterion. Both are proved below in our notation, followed by the
physical cursor argument.

\begin{ideabox}
\idea{Plan} Take a shortest word $v$ from $e$ to $p^\ast$, with $q$ letters $X$ (exchanges) and
$\rho$ letters $L,R$ (rotations), $|v|=q+\rho$. We show: (1) no pair of cards is exchanged twice;
(2) the cards split into two groups forming arcs, of sizes $a$ and $b$, and exactly the pairs inside
a group are exchanged, so $q=\binom a2+\binom b2$; (3) there are at least $ab$ rotations. Then
$|v|\ge\binom a2+\binom b2+ab=\binom n2$.
\end{ideabox}

Below, ``the pair exchanged by a letter $X$'' means the two \emph{labels} standing first when this
letter is executed.

\begin{proof}[Detailed proof of Theorem~\ref{thm:lower}]
\emph{Step 1 (no pair is exchanged twice).} Let $v=uXzXt$ where both marked letters exchange the
same labels $a,b$. The moves act on places and do not look at labels, so they commute with the
relabelling $\tau:a\leftrightarrow b$. Both marked letters act as $\tau$ and can be cancelled: $uzt$
has the same endpoint and is shorter by $2$, contradicting minimality.

\emph{Step 2 (triangle parity and two colours).} The triangle-parity observation is used in
\cite[Section~4.2]{cayleypy}; the resulting two-colour rule is Harary's balance theorem
\cite[Section~1]{harary-kabell}; see \cite[Section~5.2]{balance-proof} for a proof. We retain the direct argument in our notation. Let $E(a,b)=1$ if the pair $a,b$ is exchanged (by
Step~1, exactly once) and $E(a,b)=0$ otherwise. For any three labels
\[
E(a,b)+E(a,c)+E(b,c)\equiv1\pmod2.
\]
Indeed, look at the cyclic order of the three labels on the circle. A rotation does not change
it; an exchange of two labels of the triple reverses it; an exchange with another label does not
change it. The passage $e\mapsto p^\ast$ reverses the cyclic order of every triple, so every triple
sees an odd number of exchanges.

This gives a $2$-colouring: fix a label $z$, give it colour $0$ and give $a\ne z$ the colour
$1-E(z,a)$. The triangle rule implies that $E(a,b)=1$ exactly for pairs of the same colour. If the
colour classes have $a$ and $b$ labels ($a+b=n$), then
\[
q=\binom a2+\binom b2 .
\]

\emph{Step 3 (each colour occupies an arc).} Suppose two labels of one colour are separated on both
sides by labels of the other colour. Every exchange is monochromatic, so the colour at each physical place is invariant. Thus the
separating arcs remain in place, and the two labels never become neighbours. Yet they must be exchanged. Hence
each colour class is a contiguous arc of the circle.

\emph{Step 4 (degenerate cases).} If one class is empty, then $q=\binom n2=N$ and we are done.
Suppose a class has one label. A shortest word contains no $XX$, so a rotation separates any two
letters $X$: $q\le\rho+1$, and $|v|\ge2q-1=(n-1)(n-2)-1$, which is at least $N$ for $n\ge5$. For
$n=4$ use parity: each of $L,R,X$ is an odd permutation of four elements, while $p^\ast=(1,0,3,2)$
is even; so the length is even, and $|v|\ge5$ gives $|v|\ge6$.

\emph{Step 5 (exchanges stay inside the arcs).} Let arc $A$ occupy places $0,\dots,a-1$ and arc $B$
places $a,\dots,n-1$. The two edges between the arcs carry labels of different colours, so $X$ is
never applied there: every exchange swaps neighbouring places inside one arc. At the end the
order of labels inside each arc is reversed, and the initial and final cursor positions $c_0,c_1$
satisfy $c_0+c_1+2\equiv a\pmod n$. Indeed, the target $p^\ast$ sends a visible position $i$
to label $1-i\pmod n$, so in physical coordinates its reflection is
$z\mapsto c_0+c_1+1-z$. Reversal inside $A$ is $z\mapsto a-1-z$, giving the congruence.

\emph{Step 6 (counting exchanges).} By the classical inversion-length formula
\cite[Proposition~1.5.2]{coxeter}, reversing an arc of $a$ labels by adjacent exchanges takes
$\binom a2$ exchanges, so $q\ge\binom a2+\binom b2=M$. Since $M+ab=N$, it remains to show that there
are at least $ab$ rotations.

\emph{Step 7 (counting rotations).} Now $a,b\ge2$. Write $C\in\{0,\ldots,n-1\}$ for the physical
cursor and $H\in\mathbb Z$ for its winding number, increased when $L$ crosses $n-1\to0$ and
decreased for the reverse crossing. Project to the two arcs by
\[
(c_A,h_A)=(\min(C,a-1),H),\qquad
(c_B,h_B)=\begin{cases}(b-1,H-1),&C<a,\\(C-a,H),&C\ge a.\end{cases}
\]
For $L$, edges $0,\ldots,a-2$ advance projection $A$, and the edge $n-1$
closes its projected circle, taking $(a-1,H)$ to $(0,H+1)$.
Edges $a-1,\ldots,n-2$ similarly advance projection $B$; at the first
of these edges its state changes from $(b-1,H-1)$ to $(0,H)$.
In each case the other projection is unchanged; $R$ reverses these steps.
Thus every physical rotation makes exactly one projected cursor step,
and $\rho=\rho_A+\rho_B$. In a projected arc of size $j$ let $z_x$ be the local place
of label $x$ and set $F_x=z_x-\mathbf1_{z_x>c}+h$. An internal exchange preserves all $F_x$;
a projected rotation changes exactly one coordinate by $1$ or $-1$.
Indeed, an internal exchange at $c,c+1$ gives both positions the same
folded coordinate $c+h$. A forward step changes only the label at the
new cursor; on the step $j-1\to0$, the increase of $h$ cancels the
indicator change for every label except the label at $0$.
Consequently a projected
path from state $u$ to state $v$ costs at least $\sum_x|F_x(v)-F_x(u)|$ rotations.

Here the external cursor is $c=j-1$, where $F_x=z_x+h$.
Write $C_0,C_1\in\{0,\ldots,n-1\}$ for the physical endpoint cursors.
Step~5 gives $C_0+C_1+2=a$ or $a+n$.
In the first case both endpoints are internal to $A$, with
$c_{A,0}+c_{A,1}+2=a$, and both endpoints of $B$ are external.
In the second case both endpoints of $A$ are external. If neither
physical endpoint is $a-1$, both are at least $a$ and
$c_{B,0}+c_{B,1}+2=b$. If one is $a-1$, the other is $n-1$,
so both endpoints of $B$ are external too.
Thus each projected arc either has both endpoints external, or has
$c_0+c_1+2=j$. In the latter
case $F_x(0)+F_x(1)=j-2+h_0+h_1=:K$, independently of $x$, since
$z_x(1)=j-1-z_x(0)$ and the two indicators sum to one:
$\ind{z_x(0)>c_0}+\ind{z_x(0)\le c_0}=1$.
Moreover, its path visits the external cursor: the other arc is nontrivially reversed, so an
exchange must occur there, at which moment this projection is external. At such a state $m$,
the two path segments therefore cost at least
\[
\sum_x\bigl(|F_x(m)-F_x(0)|+|F_x(1)-F_x(m)|\bigr)
\ge\sum_x|2z_x(m)-(K-2h_m)|\ge\lfloor j^2/2\rfloor.
\]
The last inequality is the median minimization property~\cite[p.~38]{median}, applied to
$0,2,\ldots,2j-2$; the $z_x(m)$ run through $0,\ldots,j-1$. Its evaluation as
$\lfloor j^2/2\rfloor$ is retained in Appendix~\ref{app:median}.
If both endpoint cursors are external, the direct endpoint distance is
$\sum_{z=0}^{j-1}|j-1-2z+h_1-h_0|$, so the same median bound applies.

Thus $\rho\ge\lfloor a^2/2\rfloor+\lfloor b^2/2\rfloor$. If both sizes are odd, $n$ is even and
Step~5 makes $c_1-c_0$ odd. Each rotation changes cursor parity, so $\rho$ is odd, whereas the
two floors are even; this adds $1$. In all cases
\[
\rho\ge\Bigl\lfloor\frac{a^2+b^2}2\Bigr\rfloor\ge ab,
\]
because $a^2+b^2-2ab=(a-b)^2\ge0$.

Hence $|v|=q+\rho\ge\binom a2+\binom b2+ab=N$.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=.8\textwidth]{two_arcs.pdf}
\caption{The two colour classes of a shortest word $e\to p^\ast$ for $n=8$ (word found by
breadth-first search; classes of $4$ labels each). Grey numbers are places. Each class is an arc,
and the order inside each arc is reversed.}
\end{figure}

\section{Proofs and identifications for standard ingredients}\label{app:background}
This appendix recalls standard results and records their application to our conventions.
Sources are cited at each use in the main text; the checks involving the physical cursor
remain part of the application.

\subsection{Finite inversion and transposition lengths}\label{app:finite}
For adjacent transpositions we use \cite[Proposition~1.5.2]{coxeter}.
One adjacent exchange changes $I(q)$ by exactly $1$, so a word from the identity to $q$ needs
at least $I(q)$ exchanges. If $I(q)>0$, some adjacent pair is decreasing; exchanging it lowers
$I$ by $1$. Iteration sorts $q$ in exactly $I(q)$ steps. For a reversed interval of size $j$,
every pair is inverted, so $I=\binom j2$. In Appendix~\ref{app:lower}, step~6, this is applied separately to the two arcs.

The unrestricted transposition length $T=n-c(q)$, with fixed points included in $c(q)$,
is the standard cycle-count formula used in \cite[Section~2]{diaconis-graham}.
A transposition changes the number of cycles by one, so at least $n-c(q)$ are necessary.
A cycle of length $r$ is a product of $r-1$ transpositions, giving the reverse bound.
Writing $f$ for the fixed-point count and $k$ for the nontrivial-cycle count gives
$T=n-(f+k)=|\supp q|-k$. These unrestricted transpositions are not single LRX moves.

\subsection{Affine length and the preservation of rotations}\label{app:affine}
Set $F(i)=i+d_i$ for $0\le i<n$ and extend by $F(i+n)=F(i)+n$. The lift congruence makes the
residues $F(i)\bmod n$ distinct, hence $F$ is a bijection of $\mathbb Z$. Balance gives
$\sum_{i=0}^{n-1}F(i)=n(n-1)/2$. Thus $F$ is in the affine symmetric group of type
$\widetilde A_{n-1}$. We use its standard length formula~\cite[Proposition~3.1, pp.~6--7]{bjorner-brenti}:
\[
C(F)=\sum_{0\le i<j<n}\Bigl|\Bigl\lfloor\frac{F(j)-F(i)}n\Bigr\rfloor\Bigr|.
\]
This is the minimum number of periodic adjacent exchanges realizing $F$. The source uses
$1,\ldots,n$; replacing $F$ by $i\mapsto F(i-1)+1$ gives exactly our convention.
The periodic adjacent transpositions form a Coxeter system
\cite[Proposition~3.3, p.~8]{bjorner-brenti}. For an LRX word with this lifted endpoint, the
deletion property~\cite[Proposition~1.4.7]{coxeter} allows deletion of pairs of $X$ letters until exactly
$C(F)$ remain, preserving every $L/R$ letter and the lifted endpoint. Indeed, record each $X$
as the periodic adjacent transposition at the current physical cursor; deleting $X$ does not
change that cursor sequence. This reduction determines the exchange count, but a separate
construction is needed to bound the rotations.

There is also a trajectory description of deletion. If two lifted trajectories cross
twice, delete the two crossings and exchange their names between those crossings, doing
so for every periodic copy. The tokens exchanged have distinct residues, so their own
periodic copies are never identified. The endpoint and cursor walk are unchanged.
Iteration terminates, and each remaining trajectory pair crosses once precisely when
its endpoint order is inverted. Thus exactly $C(F)$ exchanges remain.

\subsection{The median estimate used for rotations}\label{app:median}
The fact that a median minimizes $\sum_i|x_i-t|$ is classical; see \cite[p.~38]{median}.
Here $x_i=2i$, $0\le i<j$. For $j=2k$ choose the median $t=2k-1$ and sum the odd numbers
on either side: the minimum is $2(1+3+\cdots+(2k-1))=2k^2$.
For $j=2k+1$ choose the median $t=2k$; the minimum is
$2(2+4+\cdots+2k)=2k(k+1)$. In either case it is $\lfloor j^2/2\rfloor$.
This numerical estimate is separate from the proof that the projected path actually visits
an external cursor in Appendix~\ref{app:lower}.

\section{Majorization notation and the lift calculation}\label{app:majorization}
We use ordinary majorization as defined in \cite[Section~3]{majorization}.
Let $d_{[1]}\ge\cdots\ge d_{[n]}$ be the sorted coordinates and
$\rho_i=(n-1)/2-i$, $0\le i<n$. The largest sum over $k$ coordinates of $d$ is
$\sum_{r=1}^k d_{[r]}$, whereas the sum of the largest $k$ coordinates of $\rho$ is
$k(n-k)/2$. Thus balance and the subset inequalities in Section~\ref{sec:tools} mean exactly
$d\prec\rho$. The definition in the cited source uses nonnegative vectors; add
$(n-1)/2$ to every coordinate of both vectors. The singleton and complementary-subset
bounds ensure nonnegativity. Rado's theorem~\cite[Theorem~7]{majorization} identifies the
resulting condition with membership in the convex hull of the permutations of
$(n-1,n-2,\ldots,0)$.

The lift-specific energy expansion is
\[
\begin{aligned}
\mathcal E(d')-\mathcal E(d)
 &=2k\sum_i d_i-2n\sum_{i\in S}d_i+nk^2-2nk^2+n^2k\\
 &=n\Bigl(k(n-k)-2\sum_{i\in S}d_i\Bigr).
\end{aligned}
\]
It uses $d'_i=d_i+k-n\mathbf1_{i\in S}$, $|S|=k$ and $\sum_i d_i=0$.
The identification with ordinary majorization is standard; verifying that this particular
phase shift remains a lift and that energy minimization gives the inequalities is the
application to our construction, retained in Section~\ref{sec:tools}.

\section{Supplementary proofs for standard results}\label{app:bruhat}
\subsection{A rank proof of the Bruhat transfer}
This appendix retains the proof of the standard lifting property
\cite[Theorem~2.1.5, Proposition~2.2.7]{coxeter} in the notation of
Lemma~\ref{lem:bruhat}.
\begin{proof}
Suppose $q$ has a descent at position $i$ and $p\preceq q$.
Sort that pair in both maps, skipping the exchange in $p$ if it has no
descent. Call the results $p',q'$. Only rank row $i$ can change.
For a threshold between $q(i+1)$ and $q(i)$ put
$A=\mathcal R_p(i-1,t)$, $B=\mathcal R_q(i-1,t)$,
$x=\ind{p(i)>t}$, and $y=\ind{p(i+1)>t}$.
Then $A\le B$ and $A+x+y\le B+1$.
The new row entries are $A+\min(x,y)$ for $p'$ and $B$ for $q'$.
If $A<B$, $A+\min(x,y)\le A+1\le B$;
if $A=B$, use $x+y\le1$.
Outside this threshold range the row for $q$ is unchanged and the row
for $p$ can only decrease. Hence $p'\preceq q'$.
Induction carries $p$ to the identity along with $q$.
Every performed exchange is a descent, so exactly $C(F)$ are performed.
Finally $p\preceq\mathrm{id}$ forces $p=\mathrm{id}$:
the identity has the smallest possible ranks $\max(0,i-t)$, and the
rank numbers determine the permutation.
\end{proof}

\subsection{Shallow involutions and noncrossing chords}\label{app:matching}
The classification used in Lemma~\ref{lem:invcap} is
\cite[Corollary~25]{berman-tenner}. Here is the retained direct calculation.
For an involution $\sigma$ with $h$ nontrivial pairs, let $J$ count unordered
pairs of chords whose four endpoints alternate in the linear order. Then
\[
 \Delta(\sigma)-I(\sigma)-h=2J.
\]
A single pair $(a,b)$ contributes $2(b-a)$ to $\Delta$ and $2(b-a)-1$
to $I$, hence one to $\Delta-I$. Contributions between two pairs are
computed by their four endpoints. Separate pairs $a<b<c<d$ paired as
$(a,b),(c,d)$ and nested pairs $(a,d),(b,c)$ give no correction;
alternating pairs $(a,c),(b,d)$ reduce the sum of the individual inversion
counts by two. Inserting a fixed position adds the same $2w$ to
$\Delta$ and $I$, where $w$ is the number of pairs crossing its cut.
Thus the formula also includes fixed points. Since $\rk(\sigma)=h$,
shallowness is equivalent to $J=0$.

\section{Complete C++17 certificate}\label{app:code}
The following is the complete program used in Section~\ref{sec:certificate}.
It requires a C++17 compiler and reads no tables or external input data.
Save the listing as \texttt{upper\_bound.cpp} and run it with assertions
enabled, as described in Section~\ref{sec:finish}.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true,numbers=left,numbersep=4pt]
// Self-contained necessary-condition certificate for LRX.
// Usage: ./certificate [1|2]; no input data or external libraries.
#include <algorithm>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <map>
#include <tuple>
#include <sstream>
#include <set>
#include <string>
using I = std::int64_t;

I floor_sqrt(I z) {
  if (z < 0) return -1;
  I lo=0, hi=z+1;
  while(lo+1<hi) { I x=lo+(hi-lo)/2; if(x*x<=z) lo=x; else hi=x; }
  return lo;
}

I ceil_sqrt(I z) {
  if (z <= 0) return 0;
  I lo=0, hi=z;
  while (lo<hi) { I x=lo+(hi-lo)/2; if (x*x>=z) hi=x; else lo=x+1; }
  return lo;
}


#include <array>
#include <vector>
#include <numeric>
#include <functional>
#include <cstdlib>
struct Local {
  std::vector<int> F,d; I f=0,inv=0,D=0,Z=0,S=0,c=0,U=0;
};
std::vector<Local> catalogue[6];
bool describe(const std::vector<int>& F,Local& z) {
  int n=F.size();z.F=F;z.d.resize(n);
  std::vector<int> id(n,-1),seen(n),load(n);
  std::vector<std::vector<int>> cycles,loads;
  for(int i=0;i<n;i++){
    z.d[i]=F[i]-i;z.D+=std::abs(z.d[i]);z.f+=F[i]==i;
    for(int j=i+1;j<n;j++)z.inv+=F[i]>F[j];
    for(int e=std::min(i,F[i]);e<std::max(i,F[i]);e++)load[e]++;
  }
  for(int e=0;e<n-1;e++)if(!load[e])return false;
  for(int i=0;i<n;i++)if(!seen[i]){
    std::vector<int> c;int j=i;do{seen[j]=1;c.push_back(j);j=F[j];}while(j!=i);
    if(c.size()>1){int k=cycles.size();for(int v:c)id[v]=k;cycles.push_back(c);}
  }
  int k=cycles.size();std::vector<std::vector<int>> reach(k,std::vector<int>(k));
  for(int j=0;j<k;j++){
    reach[j][j]=1;std::vector<int> a(n);
    for(int i:cycles[j]){
      for(int e=std::min(i,F[i]);e<std::max(i,F[i]);e++)a[e]++;
      for(int v=std::min(i,F[i])+1;v<std::max(i,F[i]);v++)
        if(id[v]>=0)reach[j][id[v]]=1;
    }
    loads.push_back(a);
  }
  for(int h=0;h<k;h++)for(int i=0;i<k;i++)for(int j=0;j<k;j++)
    reach[i][j]|=reach[i][h]&&reach[h][j];
  std::vector<int> rootLoad(n);int roots=0,qinside=0;
  for(int i=0;i<k;i++){
    bool root=std::all_of(reach[i].begin(),reach[i].end(),[](int v){return v;});
    if(root){roots++;for(int e=0;e<n;e++)rootLoad[e]+=loads[i][e];}
    else {qinside++;z.S+=*std::max_element(loads[i].begin(),loads[i].end())/2;}
  }
  assert(roots>0);
  z.U=*std::max_element(rootLoad.begin(),rootLoad.end())/2;
  z.Z=z.D-z.inv-n+z.f+k;z.c=z.Z-roots+z.S-qinside;
  assert(z.Z>=0&&z.Z%2==0&&z.c>=-1);return true;
}
void make_catalogue(){
  for(int n=2;n<=5;n++){std::vector<int> p(n);std::iota(p.begin(),p.end(),0);
    do{Local z;if(describe(p,z))catalogue[n].push_back(z);}
    while(std::next_permutation(p.begin(),p.end()));
  }
}
bool tail_ok(std::vector<I> values,I x,I p,I eps){
  std::sort(values.begin(),values.end());I sum=0;
  for(I r=1;r<=(I)values.size();r++){sum+=values[r-1];if((x+r)*(x+r+p)>eps+2*sum)return false;}
  return true;
}
bool signs_ok(const std::vector<const Local*>& parts,I f,I p,I eps,int extra=0){
  std::vector<I> pos,neg;
  for(const auto* z:parts)for(int d:z->d){if(d>0)pos.push_back(d);if(d<0)neg.push_back(-d);}
  if(extra>0)pos.push_back(extra);if(extra<0)neg.push_back(-extra);
  // x(x+p)<=eps implies -eps-2<=x<=eps+2 for p=0,1.
  for(I xp=-eps-2;xp<=eps+2;xp++){
    I xm=f-p-xp;if(xp*(xp+p)>eps||xm*(xm+p)>eps)continue;
    if(tail_ok(pos,xp,p,eps)&&tail_ok(neg,xm,p,eps))return true;
  }
  return false;
}
I cyclic_distance(I n,I a,I b){I d=std::abs(a-b);return std::min(d,n-d);}
I three_port_max(I n){
  I ans=0;
  for(I peak=0;peak<n;peak++)for(I s=0;s<n;s++)for(I t=0;t<n;t++){
    std::array<I,3> ports{0,2,peak};std::sort(ports.begin(),ports.end());I best=1000000;
    do{I value=cyclic_distance(n,s,ports[0])+cyclic_distance(n,ports[0],ports[1])
      +cyclic_distance(n,ports[1],ports[2])+cyclic_distance(n,ports[2],t);
      best=std::min(best,value);
    }while(std::next_permutation(ports.begin(),ports.end()));
    ans=std::max(ans,best);
  }return ans;
}
I attempts=0,geometry=0,creditCuts=0,bitonicCuts=0,tourCuts=0,survivors=0;
std::map<I,I> tourCache;
void refine(const std::string& row,I threshold){
  std::string clean=row;std::replace(clean.begin(),clean.end(),',',' ');std::istringstream in(clean);
  I t,m,p,f,eps,a,U,v,R,Told;in>>t>>m>>p>>f>>eps>>a>>U>>v>>R>>Told;assert(in);
  I n=2*m+p,L=n-a-v,x=L-R,B=a+t-(a>0),A=2*eps+p-f;
  assert(v-2*(t-1)<=5); // Verified for every generated scalar row, not assumed.
  std::vector<const Local*> parts;
  std::function<void(I,I)> go=[&](I left,I mass){
    if(left){
      for(I size=2;size<=std::min<I>(5,mass-2*(left-1));size++)
        for(const auto& z:catalogue[size]){parts.push_back(&z);go(left-1,mass-size);parts.pop_back();}
      return;
    }
    if(mass)return;attempts++;
    I fe=0,Ie=0,De=0,Se=0,Ce=0,Ue=0;
    for(const auto* z:parts){fe+=z->f;Ie+=z->inv;De+=z->D;Se+=z->S;Ce+=z->c;Ue=std::max(Ue,z->U);}
    I fb=f-a-fe;if(fb<0||Ue>U)return;
    if(Ue<U&&R<2*U)return;
    I cb=2*B-U-Ce-A-1-threshold;if(cb < -1)return;
    I T=2*B+m-U-2-eps-threshold-((v+a)*(v+a-1)/2-Ie)-Se;
    if(T<0||x>2*T+fb)return;
    I cap=m+p-2,qq=x/cap,rr=x%cap,S2=qq*cap*cap+rr*rr;
    I energy=std::min<I>(2*(S2/4),2*T*(T+(fb>0)));
    if(m*(m+p)-eps>2*U*(L-U)+De+energy)return;
    if((x+v+a)*(x+v+a)>4*eps+p+4*(De+energy))return;
    if(!signs_ok(parts,f,p,eps))return;
    geometry++;
    bool noUnit=!signs_ok(parts,f,p,eps,1)&&!signs_ok(parts,f,p,eps,-1);
    bool noTwo=!signs_ok(parts,f,p,eps,2)&&!signs_ok(parts,f,p,eps,-2);
    // Lemma: fixed-point-free, unit-free component has c>=0;
    // c=0 implies its root has k=Z=2 and no internal gaps.
    if(!fb&&noUnit&&(cb<0||(cb==0&&x>0))){creditCuts++;return;}
    // Lemma: if in addition no arrows of length 2 occur, nonempty
    // gaps imply c>=2. Proof uses Z>=2 per gap and bitonic Z>=4.
    if(!fb&&noUnit&&noTwo&&x>0&&cb<=1){bitonicCuts++;return;}
    // Exact exceptional route: outside two adjacent unit pairs,
    // core k=Z=2, U=4, no internal gaps, m<=10.
    if(!fb&&noUnit&&cb==0&&x==0&&t==2&&p==0&&f==0&&eps==0&&a==0&&U==4
       &&parts[0]->F.size()==2&&parts[1]->F.size()==2&&m<=10){
      if(!tourCache.count(n))tourCache[n]=three_port_max(n);
      assert(tourCache[n]<=n);assert(m-10<=0);tourCuts++;return;
    }
    survivors++;std::cout<<"SURVIVOR "<<row<<" cb="<<cb<<" fb="<<fb<<" x="<<x
      <<" noUnit="<<noUnit<<" noTwo="<<noTwo<<"\n";
  };
  go(t,v);
}


#include <algorithm>
#include <array>
#include <cassert>
#include <cstdint>
#include <iostream>
#include <numeric>
#include <vector>
using namespace std;
int fac[11];
int rank_perm(const array<int,10>& a,int n){
 int z=0;for(int i=0;i<n;i++){int c=0;for(int j=i+1;j<n;j++)c+=a[j]<a[i];z+=c*fac[n-1-i];}return z;
}
array<int,10> unrank(int z,int n){
 array<int,10>a{},left{};iota(left.begin(),left.end(),0);
 for(int i=0;i<n;i++){int k=z/fac[n-1-i];z%=fac[n-1-i];a[i]=left[k];for(int j=k;j<n-i-1;j++)left[j]=left[j+1];}return a;
}
void check_small_sizes(){
 fac[0]=1;for(int n=1;n<=10;n++)fac[n]=n*fac[n-1];
 for(int n=4;n<=10;n++){
  vector<int16_t>d(fac[n],-1);vector<int>q;q.reserve(fac[n]);q.push_back(0);d[0]=0;int diameter=0;
  for(size_t at=0;at<q.size();at++){
   int label=q[at];auto a=unrank(label,n);int next=d[label]+1;
   auto add=[&](const array<int,10>& b){int z=rank_perm(b,n);if(d[z]<0){d[z]=next;q.push_back(z);diameter=max(diameter,next);}};
   auto b=a;rotate(b.begin(),b.begin()+1,b.begin()+n);add(b);
   b=a;rotate(b.begin(),b.begin()+n-1,b.begin()+n);add(b);
   b=a;swap(b[0],b[1]);add(b);
  }
  assert(q.size()==(size_t)fac[n]);assert(diameter<=n*(n-1)/2);
  cout<<"BFS n="<<n<<" states="<<q.size()<<" diameter="<<diameter<<"\n"<<flush;
 }
}

int main(int argc, char** argv) {
  check_small_sizes();
  I threshold=argc>1?std::atoll(argv[1]):1;assert(threshold==1||threshold==2);
  std::map<std::string,std::tuple<I,I,I>> groups;
  std::set<std::string> rows;
  bool detail = false;
  I total=0, accepted=0;
  for (I t=2;t<=12;++t) {
    I checked=0, found=0;
    for (I p=0;p<=1;++p) for (I f=0;f<=t+5;++f)
    for (I eps=0;eps<=3*t+6;++eps) {
      if (f*f>4*eps+p || 2*eps+p<f) continue;
      I A=2*eps+p-f;
      for (I a=0;a<=f;++a) for (I U=1;U<=3*t+1;++U) {
        I B=a+t-(a>0), peak=2*B+t-U-A;
        if (peak<threshold) continue;
        I m0=std::max(2*t+a+1,t>=3?t*t*t-3*t*t+3*t+1:0);
        for (I m=m0;m<=1379;++m) {
          if ((m*(m+p)-eps)%2) continue;
          I n=2*m+p, cap=m+p-2;
          I v0=std::max(2*t,(2*f+t*t+2*t-eps+1)/2);
          I vmax=std::min(m-a-1,(2*B+m-U-2-threshold-eps+2*t*(t-1)-a*(a-1)/2)/(2*(t-1)+a));
          for (I v=v0;v<=vmax;++v) {
            I L=n-a-v;
            if (2*U>L) continue;
            I M=2*(t-1)*(v-t)+a*v+a*(a-1)/2;
            I cost=2*B+m-U-2-threshold-M-eps;
            if (cost<0) continue;
            I credit=4*cost*cost+2*cost;
            I ext=(v-2*t+2)*(v-2*t+2)+4*(t-1);
            I extEnergy=ext-(v%2);
            I need=2*(m*(m+p)-eps)-4*U*(L-U);
            I fix=(f>a?1:0);
            I energy=4*cost*(cost+fix);
            if(need>extEnergy+energy)continue;
            // x=L-R is the total mass of the big core's internal gaps.
            // Each piece of the square envelope is increasing in x;
            // the density expression on that piece is concave in x.
            for (I branch=0;branch<=1;++branch) {
              I lo,hi;
              if (branch==0) {
                lo=ceil_sqrt(need-ext); hi=std::min(cap,L-4);
              } else {
                lo=cap+ceil_sqrt(need-ext-cap*cap); hi=L-4;
              }
              lo=std::max(lo,need-ext-credit);
              hi=std::min(hi,floor_sqrt(2*A-2*v+1-p+2*(credit+ext))-(v+a-1));
              hi=std::min(hi,floor_sqrt(4*eps+p+2*energy+2*extEnergy)-v-a);
              hi=std::min(hi,2*cost+f-a);
              if (lo>hi) continue;
              for (I x=lo;x<=hi;++x) {
                I sq=ext+(branch==0?x*x:cap*cap+(x-cap)*(x-cap));
                assert(sq>=need);
                assert(ext+x+credit>=need);
                assert((x+v+a-1)*(x+v+a-1)+2*v-1+p-2*(credit+ext)<=2*A);
                I V=x+v;
                I density=V*V-2*sq+2*(V-1)*a+a*a+p;
                ++checked;
                if (density<=2*A) {
                  ++found;
                  std::ostringstream key, row;
                  key<<t<<","<<p<<","<<f<<","<<eps<<","<<a<<","<<U;
                  row<<t<<","<<m<<","<<p<<","<<f<<","<<eps<<","<<a<<","<<U<<","<<v<<","<<(L-x)<<","<<cost;
                  if(rows.insert(row.str()).second) {
                    auto it=groups.find(key.str());
                    if(it==groups.end()) groups[key.str()]={1,m,m};
                    else { auto &[cnt,mn,mx]=it->second; ++cnt; mn=std::min(mn,m);mx=std::max(mx,m); }
                  }
                }
              }
            }
          }
        }
      }
    }
    std::cout<<t<<" "<<checked<<" "<<found<<"\n"<<std::flush;
    total+=checked;accepted+=found;
  }
  std::cout<<"TOTAL "<<total<<" "<<accepted<<"\n";

  std::cout<<"UNIQUE "<<rows.size()<<" GROUPS "<<groups.size()<<"\n";
  for(const auto &[key,z]:groups) {auto [cnt,mn,mx]=z;std::cout<<"GROUP "<<key<<" "<<cnt<<" "<<mn<<" "<<mx<<"\n";}
  if(detail)for(const auto &row:rows)std::cout<<"ROW "<<row<<"\n";
  make_catalogue();for(const auto& row:rows)refine(row,threshold);
  std::cout<<"REFINE attempts="<<attempts<<" geometry="<<geometry<<" creditCuts="<<creditCuts
    <<" bitonicCuts="<<bitonicCuts<<" tourCuts="<<tourCuts<<" survivors="<<survivors<<"\n";
  for(const auto& [n,cost]:tourCache)std::cout<<"THREE_PORTS "<<n<<" "<<cost<<"\n";
  assert(survivors==0);
}
\end{Verbatim}

\subsection*{Reference output}
For argument \texttt{1}, the complete standard output is:
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
BFS n=4 states=24 diameter=6
BFS n=5 states=120 diameter=10
BFS n=6 states=720 diameter=15
BFS n=7 states=5040 diameter=21
BFS n=8 states=40320 diameter=28
BFS n=9 states=362880 diameter=36
BFS n=10 states=3628800 diameter=45
2 12245 867
3 7 7
4 0 0
5 0 0
6 0 0
7 0 0
8 0 0
9 0 0
10 0 0
11 0 0
12 0 0
TOTAL 12252 874
UNIQUE 757 GROUPS 14
GROUP 2,0,0,0,0,3 6 10 14
GROUP 2,0,0,0,0,4 56 8 26
GROUP 2,0,0,0,0,5 193 8 36
GROUP 2,0,0,1,0,3 7 11 15
GROUP 2,0,1,1,0,4 15 15 23
GROUP 2,0,2,1,0,4 2 21 21
GROUP 2,0,2,1,0,5 33 19 31
GROUP 2,1,0,0,0,3 21 10 16
GROUP 2,1,0,0,0,4 132 7 27
GROUP 2,1,1,0,0,3 3 14 15
GROUP 2,1,1,0,0,4 53 14 24
GROUP 2,1,1,0,0,5 230 10 36
GROUP 2,1,1,0,1,5 1 29 29
GROUP 3,0,0,0,0,8 5 48 50
REFINE attempts=13009 geometry=691 creditCuts=682 bitonicCuts=7 tourCuts=2 survivors=0
THREE_PORTS 16 16
THREE_PORTS 20 20
\end{Verbatim}

\bibliographystyle{unsrturl}
\bibliography{references}

\end{document}